\documentclass[11pt,letterpaper,reqno]{amsart}
\usepackage[margin=1in,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,booktabs,microtype,tikz}
\usepackage[unicode,breaklinks,colorlinks,linkcolor=black,citecolor=black,urlcolor=black]{hyperref}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\GL}{GL}

\DeclareMathOperator{\tr}{tr}

\DeclareMathOperator{\supp}{supp}

\DeclareMathOperator{\sgn}{sgn}
\newcommand{\C}{\mathbb C}

\newcommand{\Z}{\mathbb Z}

\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\title[The asymptotic Foulkes inequality]{A reduction of the uniform asymptotic Foulkes conjecture to five comparisons}
\author{Mingchang Liu}
\date{}
\hypersetup{bookmarksdepth=2,pdftitle={A reduction of the uniform asymptotic Foulkes conjecture to five comparisons},pdfauthor={Mingchang Liu}}
\begin{document}
\begin{abstract}
Assuming five comparisons from recent research drafts, we prove
that $h_b[h_a]-h_a[h_b]$ is Schur positive for every $b\ge a$
once $a$ is sufficiently large. Together with Brion's theorem this
leaves only finitely many possible exceptions to Foulkes' conjecture,
without an explicit bound. Independently of the five comparisons,
we prove growth and trace estimates for weight spaces of Schur modules.
For bounded $b-a$ and a range of tails, we also prove eventual
monotonicity of the multiplicity difference as $b$ increases by one
and the first row grows by $a$ boxes.
\end{abstract}
\maketitle

\section{Introduction}

Let $h_i$ and $s_\lambda$ denote the complete and Schur functions.
In characteristic zero the multiplicity of $\mathbf S_\lambda V$ in
$\Sym^b(\Sym^a V)$ is $[s_\lambda]h_b[h_a]$ when $\dim V\ge\ell(\lambda)$.
For $\lambda\vdash ab$ write
\[
 D_{a,b}(\lambda)=[s_\lambda]\bigl(h_b[h_a]-h_a[h_b]\bigr).
\]
Foulkes \cite{Foulkes} conjectured that $D_{a,b}(\lambda)\ge0$ for
$1\le a\le b$. Even when $b=a+1$, the number of rows that must be
considered grows with $a$. A threshold for each fixed dimension
does not give a threshold for these adjacent pairs.

\begin{mainthm}\label{th:main}
Assume the five comparisons in Table~\ref{tab:prior}. There is an absolute
$a_0$ such that
\[
       D_{a,b}(\lambda)\ge0
       \qquad(b\ge a\ge a_0,\quad\lambda\vdash ab).
\]
In particular, there are only finitely many pairs $(a,b)$ with $a\le b$
for which Foulkes' conjecture can fail.
\end{mainthm}

The threshold is uniform in $b$ and $\lambda$. It depends on the
thresholds in the five comparisons. We also use the rectangle estimates
of \cite[Theorems A and B]{Rect}, stated in the proof of
Proposition~\ref{prop:form} below. For each fixed
$a<a_0$, Brion \cite[Corollary~1.3]{Brion} gives the comparison for
all sufficiently large $b$. Alternatively, Peng's quadratic bound
\cite[Theorem~1.1]{PengQ} puts every possible exception in the finite
range $a<a_0$, $a<b<a^2$. Our argument gives no numerical value of $a_0$.
It concerns multiplicities and makes no assertion about injectivity
of the canonical Foulkes--Howe map \cite{Howe}.

\subsection{Two estimates independent of the five comparisons}
For a partition $\lambda$ of length at most $n$, pad by zeros and set
\begin{equation}\label{eq:spread}
 J_n=J_n(\lambda)=
    \sum_{i=1}^{\lfloor n/2\rfloor}
       \log\left(1+\frac{\lambda_i-\lambda_{n+1-i}}{n}\right).
\end{equation}
All logarithms are natural. In $V_n=\mathbf S_\lambda\C^n$, let
$K_n$ be the dimension of a weight space whose entries differ by at
most one. Such a weight is called balanced. For example, at rank three
and size eight it is a permutation of $(3,3,2)$. The definition works
at every intermediate rank between $a$ and $b$. This multiplicity
is maximal. On two letters the $\mathfrak{sl}_2$ strings show that
moving a unit from the larger entry to the smaller one cannot decrease
multiplicity if the entries differ by at least two. Iterate to balance.

\begin{mainthm}\label{th:spread}
For each $C>0$ there are $c,D>0$ with $cD>20$ such that for all
sufficiently large $n$, if $|\lambda|\le Cn^2$, $\ell(\lambda)\le n$
and $J_n\ge D\log n$, then
\[
 \frac{K_{n+1}}{K_n}\ge e^{cJ_n},\qquad
 \left|\tr(\pi\mid (V_n)_\omega)\right|
          \le K_n e^{-csJ_n}.
\]
Here the same diagram is used at rank $n+1$. The second estimate holds for every weight $\omega$ and every
permutation matrix $\pi$ stabilizing $\omega$ and moving $s\ge2$
letters.
\end{mainthm}

At a constant weight $(m^n)$ these estimates apply to all the outer
symmetries at once. For $\theta\vdash n$ let $f^\theta$ be its Specht
dimension. Then under the hypotheses of Theorem~\ref{th:spread},
with $|\lambda|=mn$,
\begin{equation}\label{eq:alltypes}
       [s_\lambda]s_\theta[h_m]
       =\frac{f^\theta K_n}{n!}\bigl(1+O(e^{-cJ_n})\bigr).
\end{equation}
Indeed, by the Cauchy identity, taking weight $(m^n)$ in the second
alphabet identifies the multiplicity space of $\mathbf S_\lambda V$
in $(\Sym^m V)^{\otimes n}$ with $(V_n)_{(m^n)}$, equivariantly for
permutation of the factors \cite{Gay,Howe}. We use ordinary permutation
matrices. With determinant-one lifts as in \cite[\S4]{Gay}, the
correcting diagonal contributes $\sgn(\pi)^m$. Take the inner product
with the Specht character. Its modulus is at most $f^\theta$, and
$\sum_{s\ge2}n^s e^{-csJ_n}=O(e^{-cJ_n})$.
For a general weight the error estimate is relative to $K_n$,
which may be much larger than the dimension at that weight.

\subsection{A growing first row}
We keep the tail $\beta=(q,\tau)$ fixed for two consecutive orders,
allowing it to vary with $a$. Put $t=|\tau|$, $U=q+t$ and
$\lambda(N)=(aN-U,\beta)$. Write $D_N(\beta)=D_{a,N}(\lambda(N))$
whenever this defines a partition. Nonnegativity of $D_N$ does not
compare two successive values. The proof gives such a comparison
even for tails of size much larger than $a$.

\begin{mainthm}\label{th:increment}
Let $a\to\infty$, $a<N\le2a$, and suppose that for fixed $c_q,c_*>0$
the partitions $\beta=(q,\tau)$ satisfy
\begin{equation}\label{eq:window}
    U=o(a^2),\qquad q\ge c_q a^2/(\log a)^2,\qquad
    c_*a\le t=o\bigl(a^2/(\log a)^2\bigr).
\end{equation}
If $N-a$ is bounded, then eventually
\[
                   D_N(\beta)\ge D_{N-1}(\beta).
\]
Under the assumptions of Theorem~\ref{th:main} the conclusion holds
throughout $a<N\le2a$.
\end{mainthm}

The assertion is along every sequence satisfying \eqref{eq:window}.
The threshold may depend on $c_q,c_*$ and the rates in the two
little-oh estimates, and in the first assertion on the gap bound.

For example, take $q=\lfloor a^2/\log a\rfloor$ and $\tau=(a)$.
For each fixed $d\ge1$ the comparison holds at $N=a+d$ for all large
$a$, without the five comparisons. Both restored first rows are legal
since $U=o(a^2)$. The conclusion at $d=1$ is ordinary positivity,
since $D_a=0$. For this example the last row of Table~\ref{tab:prior}
also predicts that case, since $t=a$.

\subsection{Plan of the proof}
A possible failure must have small $J_a$. This follows by applying
Theorem~\ref{th:spread} at successive ranks, where the gain must pay
for the ratio $b!/a!$. Small spread allows two different shapes.
The bulk of the diagram can lie near a rectangle, or a few long rows
can carry almost all the boxes. Section~\ref{sec:reduction} uses the
comparisons in Table~\ref{tab:prior} and \cite{Rect} to leave just one long row. Section~\ref{sec:spread}
proves Theorem~\ref{th:spread}.

For one long row we keep the tail fixed and pass from $N-1$ to $N$.
On one side we add a factor, on the other we raise a degree bound.
After removing the largest degrees we interchange the number of
remaining factors and their degree bound. If this decreases a needed
coefficient, we obtain a counterexample with a smaller gap.
Section~\ref{sec:descent} shows why the smaller order stays large.
At the last pair we redistribute the degrees of the factors.
Sections~\ref{tr:section} and~\ref{tr:redistribute} construct the
linear maps. Sections~\ref{su:section} and~\ref{te:section} count
their contributions at a fixed tail. An error measured against the
entire coefficient would give no information when the two sides nearly
agree. Instead the comparison leaves a fixed fraction of a specified part
of the target multiplicity unused. We bound the error relative to
that same part, even when it vanishes.

We use the symmetric function conventions of \cite{Mac}, and the
branching and highest weight conventions of \cite{Fulton,FH}.
The symbols $\lesssim$ and $\gtrsim$ allow constants independent of
the varying indices, with dependence on fixed parameters understood.
\section{What a counterexample would have to look like}\label{sec:reduction}

A comparison is automatic when $a=b$ or $\ell(\lambda)>a$.
In the latter case the subtracted coefficient is zero by the horizontal
strip rule, since $h_a[h_b]$ is a summand of $h_b^a$. We may therefore
suppose $b>a$ and pad to length $a$. For this section write
\[
  g=b-a,\qquad L=\log a,\qquad \mu=\lambda_{\lfloor a/2\rfloor+1},
  \qquad\lambda=(ab-U,q,\tau),\quad t=|\tau|,\quad U=q+t.
\]
Let $S=[s_\lambda]h_a[h_b]$ and $T=[s_\lambda]h_b[h_a]$.

\begin{table}[ht]
\caption{The five comparisons used in Theorem~\ref{th:main}.
Each row asserts $S\le T$ at every height for sufficiently large $a$,
with $\delta>0$ fixed wherever it occurs.}
\label{tab:prior}
\centering
\begin{tabular}{@{}ll@{}}
\toprule
Condition & Source\\
\midrule
$b\ge (1+\delta)a$ & \cite[Theorem~1]{Ratio}\\
$q\ge\delta a^2$ & \cite[Theorem~1]{Second}\\
$\lambda_1\ge\delta a^2$ and $t\ge a^{9/5}L^5$ & \cite[Theorem~1]{Minors}\\
$U\le a^2/(10^{14}L^2)$ & \cite[Theorem, Eq.~(1)]{Redistribute}\\
$t\le a+a/(10^8 L^{2/3})$ & \cite[Theorem~1]{Pole}\\
\bottomrule
\end{tabular}
\end{table}

All five drafts are in \texttt{Vandamnson/foulkes-research-results}.
The references link to a fixed revision. The drafts include proofs
and report that independent review is pending. We use their statements
as hypotheses.

Peng \cite{Peng} proved the asymptotic comparison in each fixed
dimension. We follow the reduction in \cite[\S9]{Rect}, using
Theorems A and B there near a rectangle. Theorem~\ref{th:spread}
proves the growth and trace estimates proposed in
\cite[\S\S9.1, 10.2]{Rect}, with a trace bound also for nonconstant
weights. For related tests using variance and truncation of long
rows see \cite{Clipping,Growth}. The first three rows of
Table~\ref{tab:prior} let us avoid the separate comparisons for
several long rows in \cite{Rect}.

\begin{proposition}\label{prop:form}
Assume the first three comparisons. Along any sequence with $a\to\infty$
and $S>T$, one has
\[
 b/a\longrightarrow1,\qquad U=o(a^2),\qquad t=o(a^2/L^2).
\]
\end{proposition}
\begin{proof}
The first two comparisons imply $b/a\to1$ and $q=o(a^2)$, by passing
to a subsequence if either assertion fails. This alone would still
allow most of the diagram to lie below the first row.

We claim that
\begin{equation}\label{eq:twobounds}
                    J_a=O(L),\qquad g\mu=O(aL).
\end{equation}
For $a\le n\le b$ the paired differences in \eqref{eq:spread} can
only increase on padding, so concavity gives $J_n\ge(a/n)J_a$.
If $J_a/L$ tends to infinity on a subsequence,
Theorem~\ref{th:spread} gives
$\log(K_b/K_a)\ge cgJ_a/2$ eventually. The constant is uniform since
$ab\le2n^2$. As $\log(b!/a!)\le g\log(2a)$, formula
\eqref{eq:alltypes} at the two endpoints with trivial outer character
gives $T>S$, a contradiction.

If $g\mu/(aL)$ tends to infinity on a subsequence, put
$r=\lfloor a/3\rfloor$ and $v=\log(1+\mu/b)\ge\mu/(3b)$,
using $\mu\le2b$. The $g$ new zero rows at rank $b$ give
$J_b\ge v\min(g,r)$, so $J_b/L\to\infty$. In the Weyl dimension
formula the $rg$ pairs between the first $r$ and the new rows give
\[
 \log\frac{\dim V_b}{\dim V_a}\ge rgv .
\]
This exceeds any fixed multiple of $aL$ eventually. Counting weights
and using \eqref{eq:alltypes} at $b$ gives
$T\ge\dim V_b/(2b!(1+ab)^b)>\dim V_a\ge S$. This proves
\eqref{eq:twobounds}.

Suppose $\mu\ge2a^{1-10^{-6}}$ infinitely often. If
$\lambda_1\ge b+2a^{0.98}$, then \cite[Theorem B]{Rect} gives
$T\ge S$ for all sufficiently large $a$. Indeed $g\ge1$, and the
remaining hypotheses $J_a\le B L$, $g\mu\le C a L$ hold for some
fixed $B,C>0$ by \eqref{eq:twobounds}.
Otherwise the excess $E_0=\sum_{i\le a}(\lambda_i-b)_+$
is at most $2a^{1.98}$. It equals the deficit, which is at least
$(a/2)(b-\mu)_+$ since at least half the rows have length at most
$\mu$. Thus $\mu\ge b-4a^{0.98}$. Hence $g=O(L)$ and $\lambda_1\le2a$
eventually. Pairing around the median and using the chord bound for
$\log(1+x)$ on $[0,2]$ gives
\[
 E_0\le\sum_{i=1}^a|\lambda_i-\mu|
    =\sum_{i\le a/2}(\lambda_i-\lambda_{a+1-i})
    \le\frac{2a}{\log 3}J_a=O(aL).
\]
The first inequality bounds the excess when $\mu\le b$ and the
deficit otherwise. For fixed $C$ large enough we have $g\le CL$
and $E_0\le CaL$. By \cite[Theorem A]{Rect} these imply $T\ge S$
for all sufficiently large $a$. Thus eventually
$\mu<2a^{1-10^{-6}}$. In particular $\mu L^2/a\to0$, since
$L^2/a^{10^{-6}}\to0$.

At most $O(1)$ of the differences $d_i=\lambda_i-\lambda_{a+1-i}$
exceed $a^{3/2}$, by \eqref{eq:twobounds}. The rest sum to $O(a^{3/2})$
since $x/\log(1+x/a)$ increases. Outside the first row each exceptional
difference is at most $q$, and every paired lower part is at most
$\mu$. Consequently
\[
       U\le a\mu+O(q)+O(a^{3/2})=o(a^2).
\]
In particular $\lambda_1\ge a^2/2$ eventually. The third comparison
now gives $t<a^{9/5}L^5=o(a^2/L^2)$.
\end{proof}
\section{Growth at a balanced weight}\label{sec:spread}

We prove Theorem~\ref{th:spread}. We use $U(n)$ on the Schur module
$V=\mathbf S_\lambda\C^n$ and write $\chi_\lambda=\tr_V$.

Here is the reason for working with small groups of letters. Restriction
to $r$ letters usually gives a representation of very large dimension
in rank $r$, even when the original dimension is modest in rank $n$.
In such a constituent we can either split a letter, gaining many tableaux,
or estimate a trace by placing the moved eigenvalues next to these
$r$ letters. We shall take $r$ proportional to $J_n$, with a small
constant of proportionality.

\subsection{An estimate for separated eigenvalues}
The next bound concerns the whole character. It will control the
exceptional constituents in the restriction.

\begin{lemma}\label{lem:spectrum}
Fix $C,\alpha,u>0$. Suppose $|\lambda|\le Cn^2$ and $W\in U(n)$ has
two disjoint groups of eigenvalues of size at least $\alpha n$ each,
with every cross distance at least $u$. For all large $n$,
\[
        |\chi_\lambda(W)|/\dim V\le \exp(-c nJ_n),
\]
where $c>0$ depends only on $C,\alpha,u$.
\end{lemma}

\begin{proof}
Take $W$ diagonal. Let $Q_j$ be the first $j$ columns of a Haar unitary,
$P_j=Q_jQ_j^*$ and $X_j=\|(I-P_j)WQ_j\|_F^2$, with the Frobenius norm.
A highest vector is the tensor product of the first $j$ exterior vectors
with multiplicities $\lambda_j-\lambda_{j+1}$, where $\lambda_{n+1}=0$.
By Schur's lemma, averaging its matrix coefficient gives
the flag integral (cf.\ \cite[\S2, (4)]{Flow})
\[
 \frac{\chi_\lambda(W)}{\dim V}
   =\mathbb E\prod_{j=1}^n
        \det(Q_j^*WQ_j)^{\lambda_j-\lambda_{j+1}} .
\]
The absolute determinant is at most $\exp(-X_j/2)$ by the singular
values. We show first that, for $j_0=\min(j,n-j)>0$,
\begin{equation}\label{eq:frame}
                 \mathbb E e^{-nX_j/2}\le e^{-c_1 n j_0}.
\end{equation}

Write $F,G$ for the separated coordinate sets. Expanding the squared
norm of the commutator of $W$ and $P_j$ gives
$X_j\ge u^2\|(P_j)_{F,G}\|_F^2$. We give the small probability estimate
for this block, since a bound exponential in $n$ alone would lose the
factor $j_0$.

For an $N$ by $l$ Haar orthonormal frame $Y$ and a set $B$ of $s\ge\beta N$
rows,
\begin{equation}\label{eq:gauss}
 \Pr\{\|Y_B\|_F^2\le \epsilon l\}
            \le 2(C_0\epsilon/\beta)^{sl}
\end{equation}
for small $\epsilon>0$ and an absolute $C_0$. In the polar decomposition
$Z=YR$ of a standard complex Gaussian matrix, the factors are independent
by invariance. With probability at least $1/2$ one has
$\|R\|\le C_1\sqrt N$. Indeed, use a $1/2$-net of size at most $5^{2l}$
on the unit sphere and the bound $2^N e^{-v/2}$ for the probability that
the squared norm at a fixed unit vector exceeds $v=C_1^2N/4$.
On this event a small block of $Y$ gives
$\|Z_B\|_F^2\le C_1^2N\epsilon l$. The lower tail at $zsl$ of a sum of
$sl$ mean-one exponentials is at most $(ez)^{sl}$ for $0<z<1$.
This proves \eqref{eq:gauss}.

Pass to the complementary projection if needed, so $j=j_0$.
Shrink $F$ to size $f\le n/8$ still proportional to $n$. By
\eqref{eq:gauss}, $D=(P_j)_{F,F}$ has trace at least $\delta j$ except
with probability at most $e^{-c_2nj}$, for fixed small $\delta>0$.
At least $\lceil\delta j/2\rceil$ eigenvalues then exceed or equal
$\delta/2$, since $D$ has rank at most $j$ and norm at most one.
Put $l=\lceil\delta j/4\rceil$. If $l$ eigenvalues exceed $1-\epsilon$,
some $l$-frame supported on $F$ projects under $I-P_j$ to squared norm
at most $\epsilon l$. A net of such frames of radius $\sqrt{\epsilon l}$
in Frobenius norm has size at most $(1+2/\sqrt\epsilon)^{2fl}$ by
volume packing. For each net frame the projection has the norm law of
$n-j$ rows of a Haar frame. By \eqref{eq:gauss} the probability is at most
\[
  2(1+2/\sqrt\epsilon)^{2fl}(8C_0\epsilon)^{(n-j)l}
        \le e^{-c_3nj}
\]
for sufficiently small fixed $\epsilon$, as $n-j-f\ge3n/8$.
Thus $D-D^2$ has at least $l$ eigenvalues at least $\delta\epsilon/2$
outside these exceptions. This is the Gram matrix of $(P_j)_{F,F^c}$
on the left. Rotate $F^c$ independently, preserving the distribution
of the projection. The corresponding $l$ right singular vectors form
a Haar frame there. Their squared mass on $G$ is at least a fixed
multiple of $l$ except with probability $e^{-c_4nj}$, by
\eqref{eq:gauss}. This proves \eqref{eq:frame}.

Set $d_i=\lambda_i-\lambda_{n+1-i}$ and
$A=\sum_{i\le n/2}\min(1,d_i/n)$. Among the diagram columns keep at
most $n$ with largest $j_0$, where $j$ is the column height.
Their $j_0$ sum to $nA$, since $d_i$ columns have $j_0\ge i$.
H\"older's inequality with exponent $n$ and \eqref{eq:frame} bound the
normalized trace by $e^{-c_1nA}$. This loses information on rows
much longer than $n$.

To recover it let $m=\lfloor n\min(\alpha/2,1/10)\rfloor$ and
choose $B>2C+2$ so large that $k=\#\{i:\lambda_i>Bn\}\le m/4$.
Put $a_i=(\lambda_i-Bn)/2$ for $i\le k$ and
$H=\sum_{i\le k}\log(1+a_i/n)$. The paired lower rows have length
at most $2Cn$, so $A\ge k$ and $J_n\le C_B A+H$. It remains to treat
$H$ larger than a sufficiently large fixed multiple of $A$.
Write $Q=Q_k$, with columns $q_i$. For $j\le k$,
$X_j\ge\sum_{i\le j}\|(I-P_k)Wq_i\|^2$. Summing over the column
multiplicities bounds the normalized trace in modulus by
\[
 \mathbb E_Q\exp\left(-\sum_{i\le k} a_i\|(I-P_k)Wq_i\|^2\right).
\]
Introduce a $k$ by $k$ matrix $R$ of independent complex Gaussians
of variance $1/n$. Completing squares shows that
\[
 \mathbb E_R e^{-\sum_i a_i\|Wq_i-QRe_i\|^2}
 =\exp\left(-\sum_i a_i\|(I-P_k)Wq_i\|^2-kH
       -\sum_i\frac{na_i}{n+a_i}\|Q^*Wq_i\|^2\right).
\]
We pay the factor $e^{kH+nk}$ once, before integrating over the rows.

For fixed $R$ retain $2m$ rows of $Q$ in separated pairs. Their joint
density at $Z$, on $Z^*Z<I$, is
\[
 \pi^{-2mk}\prod_{i=1}^k\frac{(n-i)!}{(n-i-2m)!}
                    \det(I-Z^*Z)^{n-2m-k}.
\]
Indeed the $i$th column, given its predecessors, is uniform on their
orthogonal complement. Its selected entries have the law of the first
$2m$ coordinates on a complex unit sphere in dimension $n-i+1$,
multiplied by $(I-Z_{<i}Z_{<i}^*)^{1/2}$. The density of those
coordinates is proportional to $(1-\|z\|^2)^{n-i-2m}$ by polar
integration. The Jacobians and these powers telescope by the determinant
lemma. Since $2m+k\le n/2$, the displayed density is bounded by
$2^{2mk}$ times that of independent complex Gaussians of variance $2/n$.

Drop the other rows in the negative exponent. With
$D'=\operatorname{diag}(a_i)$ and $A_z=(zI-R)D'(zI-R)^*$, the Gaussian
integral for a row of phase $z$ is $\det(I+2A_z/n)^{-1}$.
For a separated pair $z,w$ we have
$A_z+A_w\succeq |z-w|^2D'/2$ by completing the square. Also
$\det(I+X)\det(I+Y)\ge\det(I+X+Y)$ for positive semidefinite $X,Y$,
by factoring out $I+X$ and cycling the remaining factors.
Each pair therefore costs at most $\exp(-H+O_u(k))$.
The bound, uniform in $R$, is $\exp(O_u(nk)-(m-k)H)$.
Since $k\le A$, this proves the remaining case.
\end{proof}

\subsection{Finding large constituents}
We need a local estimate on $r$ fixed letters and $l$ additional
letters. Its proof is in Appendix~\ref{sec:angular}. A central operator
on the fixed letters acts by a scalar on each irreducible $U(r)$-type.

\begin{lemma}\label{lem:filter}
Fix two arcs of the unit circle separated by a positive distance and
a constant $\rho>0$. There is a constant $M\ge40$ such that for
all sufficiently large $r$ a central positive contraction $B$ on
the fixed letters has the following properties for polynomial
types of largest part at most $e^{3r}-1$.
\begin{enumerate}
\item On $U(r)$-types of dimension at least $e^{Mr^2}$, $B\le e^{-1024r^2}I$.
\item Suppose $2\le l\le r$ and at least $\rho l$ of the additional
phases lie in each arc. For a $U(r+l)$-type $\xi$, insert $I-B$ in
its trace at these phases and the $r$ torus variables. Every Fourier
coefficient in those variables has modulus at most
$e^{-1024rl}K(\xi)$, where $K(\xi)$ is the largest weight multiplicity.
\end{enumerate}
The operator may be chosen uniformly for a fixed finite list of arc pairs.
\end{lemma}

A monomial unitary on the $s$ letters moved by a permutation has trace
zero there. Hence its eigenvalues have mean squared chord distance two
over ordered pairs. At least a third of the pairs have distance at least
one. Subdivision into 32 equal arcs gives two arcs as in the lemma
with fixed positive fractions. Fix the lemma's constants now, allowing
half those fractions for rounding.

Write $J=J_n$ and $r=\lfloor J/L_0\rfloor$ for a sufficiently large
constant $L_0$. We shall require $J\ge D\log n$, choosing $D$ after $L_0$.
As $J\le Cn$, we may arrange that $\log n\le r\le n/64$.
Counting weights gives $\dim V\le(1+Cn^2)^nK_n\le e^{3nr}K_n$.

Take $m$ disjoint blocks of $r$ letters with $n/16\le mr\le n/4$.
Call a block type small if its dimension is below $e^{Mr^2}$.
The joint projection to small types in every block has trace at most
\begin{equation}\label{eq:projection}
                         \dim V e^{-1024mr^2}.
\end{equation}
To see this, integrate the character over $m$ independent Haar blocks
against their projection kernels. Each kernel is the sum of conjugate
characters weighted by their dimensions and is bounded by
$e^{(2M+3)r^2}$ by counting possible types.
If at least $mr/8$ block eigenvalues are at chord distance $\ge u$ from
one, apply Lemma~\ref{lem:spectrum} with the remaining identity block
and $\alpha=1/128$. Otherwise at least half the blocks have at least
$3r/4$ eigenvalues within $u$ of one. On each such block the Weyl
integration formula bounds this probability by
\[
       2^{r+r(r-1)}u^{\lceil3r/4\rceil(\lceil3r/4\rceil-1)}
\]
by selecting the indices and bounding the Vandermonde factors.
Sum over at most $2^m$ choices. Choose $u$ small enough in terms of $M$,
then $L_0$ large enough that the gain $c nJ$ in the other case absorbs
the kernels and the exponent in \eqref{eq:projection}. This proves
\eqref{eq:projection}.

\subsection{Splitting one letter}
Take $m=\lfloor n/(4r)\rfloor$. At a fixed balanced weight, at least
$K_n/2$ dimensions lie outside the projection in \eqref{eq:projection}.
Thus some block has at least $K_n/(2m)$ dimensions on large types.
Each such type $\gamma$ satisfies $\log K(\gamma)\ge (M-3)r^2$ by
counting weights. Inserting a zero part gives a gain of at least
$e^{10r}$ by Lemma~\ref{lem:insert} below. Indeed the width costs
at most $3r$ in its logarithmic bound. Restrict to the block and
its complement and enlarge the block by one letter. All the old
Littlewood--Richardson multiplicities persist. The total weight on
the block was fixed, so the same balanced content on the enlarged
block works for every summand. Keeping the other coordinates gives
$K_{n+1}\ge e^{10r}K_n/(2m)\ge e^{8r}K_n$.

\subsection{Permutations of small support}
Extract the weight $\omega$ by integrating the trace of a diagonal
unitary times $\pi$ against the corresponding torus monomial.
At each point of the moved torus we extract the fixed-letter
frequencies first, so the grouping below may depend on that point.
For $s=|\supp\pi|\ge n/16$, Lemma~\ref{lem:spectrum} gives an upper
bound $e^{-10rs}K_n$ after enlarging $L_0$. Otherwise diagonalize on
the moved letters and divide their phases into $h=\lceil s/r\rceil$
groups. If $h>1$, distribute the two selected arcs first and then the
remaining phases, cyclically without restarting. In this case each group has size
between $r/3$ and $r$ and retains the required fractions. If $h=1$
keep all $s$ phases together.

On $N_0=\lfloor n/(4r)\rfloor$ disjoint fixed blocks expand
$I=B+(I-B)$ in order until $h$ factors $I-B$ have appeared or the
blocks run out. The factors commute with the fixed weight projections.
Recording the positions of $I-B$, padded with zeros, gives at most $n^h$
terms. For a term with $h$ such factors pair their blocks with the moved
groups. Restrict the representation to these pairs and the remaining
fixed letters. On the latter the trace at the specified weight is
bounded by its dimension, since the remaining operators are commuting
positive contractions. Apply Lemma~\ref{lem:filter} to each pair.
For fixed totals choose one balanced content on each pair and keep
the prescribed content on the complement. The sum of the products of
multiplicities over all branching summands is the multiplicity of
this one global weight, hence at most $K_n$. Summing over the totals
and choices of blocks gives
\[
             n^h(1+Cn^2)^h e^{-1024rs}K_n .
\]

Every other term contains $k\ge N_0-h+1\ge n/(8r)$ factors $B$.
Its absolute trace is bounded by the trace of their product. Either
at least half those blocks have large types or some $\lceil k/2\rceil$
of them have small types. Apply the scalar estimate in the first case
and \eqref{eq:projection} to each possible subset in the second.
The bound for all such terms is
\[
       n^h \dim V\max_{k\ge n/(8r)}(1+2^k)e^{-512kr^2}.
\]
Both sums together are at most $e^{-10rs}K_n$ for large $n$,
also after integration on the moved torus. Since $r\ge J/(2L_0)$, we may take $c=4/L_0$ and $D\ge6L_0$ sufficiently
large in Theorem~\ref{th:spread}.
\section{Descent along the first row}\label{sec:descent}

Here we prove Theorems~\ref{th:main} and~\ref{th:increment}
from Proposition~\ref{te:terminal} below. The descent keeps
the smaller order asymptotically unchanged even if the number of
steps is unbounded.

\subsection{The two increments}
We recall the increments and stopping rule of
\cite[(9.4), \S9.3]{Rect}. For an alphabet $X$ set
\[
 E(X)=\prod_{x\in X}(1-x),\quad P_H(X)=\sum_{i=1}^H h_i(X),\qquad
 C_{M,H}=E h_M[1+P_H],\quad B_{M,H}=E h_M[P_H].
\]
We call each of the $M$ factors in the symmetric power a slot.
Its degree is bounded by $H$. In $C$ the degrees may be zero,
and in $B$ they must be positive. Use enough variables for each
coefficient under consideration.

For a partition $\nu$ with $MH-|\nu|\ge\nu_1$ we have
\begin{equation}\label{eq:restore}
       [s_\nu]C_{M,H}=[s_{(MH-|\nu|,\nu)}]h_M[h_H].
\end{equation}
Indeed, in the alphabet $1+X$ the inner function becomes $1+P_H$.
Factor the Weyl denominator into the denominator on $X$ and the
factors $1-x$ for the distinguished first letter. Homogeneity
specifies its exponent from the remaining ones, giving
\eqref{eq:restore}.

Keep $\beta=(q,\tau)$ fixed and let $U=|\beta|=o(a^2)$.
The two ways of increasing $N-1$ to $N$ give
\begin{align}
 C_{N,a}-C_{N-1,a}&=B_{N,a},\notag\\
 C_{a,N}-C_{a,N-1}&=I_N,\qquad
 I_N=\sum_{j=1}^a h_j[h_N]C_{a-j,N-1}.
 \label{eq:increments}
\end{align}
The first identity discards the terms with an empty slot. The second
groups terms by the positive number $j$ of slots attaining degree
$N$. Therefore
\begin{equation}\label{eq:diff}
       D_N(\beta)-D_{N-1}(\beta)=[s_\beta](B_{N,a}-I_N).
\end{equation}
Figure~\ref{fig:path} shows why comparing one increment suffices.
Since $D_a=0$, if $D_b<0$ some $a<N\le b$ gives a negative
right hand side. We shall not sum asymptotic errors over this interval.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=.85,>=stealth,font=\small]
\draw[->] (0,0)--(5.4,0) node[right]{$M$};
\draw[->] (0,0)--(0,5.4) node[above]{$H$};
\draw[gray,densely dashed] (0,0)--(4.7,4.7) node[above right,black]{$M=H$};
\foreach \z/\tickname in {2/{N-1},3.2/N,4.6/b}
  \draw (\z,0)--(\z,-.08) node[below]{$\tickname$}
      (0,\z)--(-.08,\z) node[left]{$\tickname$};
\draw[dotted] (3.2,0)--(0,3.2) node[pos=.28,above right]{$D_N(\beta)$};
\draw[thick,->] (2,0)--(3.2,0) node[pos=.07,above,inner sep=1.7pt]{$B_{N,a}$};
\draw[thick,->] (0,2)--(0,3.2) node[pos=.07,right,inner sep=1.7pt]{$I_N$};
\fill (0,0) circle (1.5pt) node[below left]{$(a,a)$}
      (3.2,0) circle (1.5pt) (0,3.2) circle (1.5pt);
\end{tikzpicture}
\caption{Reflection in $M=H$ pairs $(N,a)$ with $(a,N)$.
The difference of the coefficients $[s_\beta]C_{M,H}$ at these
points is $D_N(\beta)$. The arrows show the increments before
coefficient extraction. Positions are schematic.}
\label{fig:path}
\end{figure}

\subsection{The first stop}
Fix an integer $K\ge1800$ and put $d=N-a$. In a term of $I_N$
expose all slots of degrees $N,N-1,\ldots$ in order, including
empty degree levels. After $s$ levels let $c$ be the number of
exposed slots, counted with multiplicity. Stop at the first equality
\begin{equation}\label{eq:stop}
                    s=c+\min(d,Kc).
\end{equation}
Initially $c\ge1$. At each new level $s$ increases by one and
the right side never decreases. Thus we cannot pass from below
to above without equality. Just before level $s\ge2$ the preceding count $c'$
satisfies $s-1<c'+d$. Thus all newly exposed degrees are
$N-s+1>a-c'$. If $P$ is their cumulative sum through the current
level, ordering the slots by arrival gives
\begin{equation}\label{eq:potential}
              U\ge P\ge ca-c(c-1)/2\ge ca/2
\end{equation}
on any contributing branch. The first inequality holds because the
remaining factor has no negative degrees. Thus $c\le2U/a=o(a)$,
and a branch cannot continue past $2(K+1)U/a+1=o(a)$ levels.
Here and below bounds on the number of levels are rounded up.

With $n_i$ exposed slots of degree $i$ the stopped expression is
\[
       \left(\prod_{i=N-s+1}^{N} h_{n_i}[h_i]\right) C_{a-c,N-s}.
\]
Replace the last factor by $C_{N-s,a-c}$. We call this an
\emph{exchange}. Proposition~\ref{te:terminal} asserts that under
\eqref{eq:window}, if all these exchanges preserve or increase
the needed coefficients, then $[s_\beta]I_N\le[s_\beta]B_{N,a}$
eventually for $a<N\le2a$.
Only shapes $\nu\subseteq\beta$ of size $U-P$ can matter in the
residual factor, by the Littlewood--Richardson rule.
We have $N-s\ge a-c$ and $(a-c)^2>2U$ eventually, so
\eqref{eq:restore} applies in both orders. If $d\le Kc$ this is
the identity. Otherwise failure of the coefficient inequality for
any needed $\nu$ gives a genuine negative Foulkes difference at
\[
       a'=a-c,\qquad b'=N-(K+1)c,\qquad \beta'=\nu .
\]
We have $0<b'-a'=d-Kc<b-a$ and $b'\le2a'$ if $b\le2a$.
Writing $U'=|\nu|$ and $t'=|\nu|-\nu_1$, we obtain
\begin{equation}\label{eq:invariant}
 (a')^2-2U'-(a^2-2U)=2P-2ac+c^2\ge c,\qquad t'\le t.
\end{equation}
The last inequality is containment below the first row of the tail.

\begin{proof}[Proof of Theorem~\ref{th:main}]
Suppose there is a sequence of failures with $a\to\infty$.
Use Proposition~\ref{prop:form}, so $b\le2a$ eventually.
At each failure, if any exchange for any $a<N\le b$ fails, pass
to the smaller failure just constructed. At every stage the smaller
order is at least $\sqrt{a_{\rm init}^2-2U_{\rm init}}$ by
\eqref{eq:invariant}, hence is asymptotic to its initial value.
Since $U$ and $t$ do not increase, the estimates permitting each
step persist. The positive integer gap decreases, so we arrive at a
failure where all required exchanges hold.

Use the parameters of these last pairs. The last two rows of
Table~\ref{tab:prior} imply
\[
               U>\frac{a^2}{10^{14}\log^2 a},\qquad t>a.
\]
Thus $q=U-t\ge a^2/(2\cdot10^{14}\log^2a)$ eventually, as
$t=o(a^2/\log^2a)$. Choose one negative increment at each last pair.
Proposition~\ref{te:terminal} applies to this sequence and contradicts
\eqref{eq:diff}. This proves the comparison. The finiteness assertion
follows as in the introduction.
\end{proof}

\begin{remark}
One can replace the last row of Table~\ref{tab:prior} by the
weaker comparison of \cite[Theorem~2]{Area}. That statement gives
eventual nonnegativity along sequences with $b>a$, $q=o(a^2)$
and $t\le a/64$. Since $q\le U=o(a^2)$ at the last pairs, a
subsequence with $t\le a/64$ is excluded. Use $c_*=1/64$ in
Proposition~\ref{te:terminal}.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{th:increment}]
For bounded $N-a$, take $K$ at least that bound. Every exchange is
then the identity. In the general case under the stated hypotheses
apply Theorem~\ref{th:main} at every residual pair, since $a-c\sim a$
uniformly. In either case Proposition~\ref{te:terminal} and
\eqref{eq:diff} give the assertion.
\end{proof}
\section{Harmonic representatives}\label{tr:section}

We adapt the translation Laplacian and exterior Pieri calculation
of Peng \cite[\S2.2, Lemma~2.2]{Peng} to positive slots, keeping a
quantitative estimate for the projection.
The factor $E(X)$ in $B_{M,H}$ and $C_{M,H}$ is alternating.
We need to split off individual factors of the symmetric power and
compare the resulting multiplicities. We first realize these characters
on actual spaces. The estimate making this possible will also bound
the loss when we project back to the spaces after a change of degree.

Work over $\mathbb C$ with an alphabet $X$ of dimension large enough
for the degrees in question. We use the same letter for the underlying
space. Write $F\preceq G$ for character containment, degree by degree.
All assertions about $B,C$ in this section are through total degree
$U=o(a^2)$. A \emph{slot} of cap $H$ is the space
\[
 V=\bigoplus_{i=b_0}^H P^{H-i}\Sym^i X,
\]
where the homogenizing variable $P$ has degree zero. We call a slot
full if $b_0=0$ and positive if $b_0=1$. In a tensor product use a
separate copy of the variables in each slot. For monomials use the
Fischer inner product, with squared norms the products of the exponent
factorials. Sum the adjoint operators
\[
 R_j=x_j\partial_P,\qquad L_j=P\partial_{x_j}
\]
over the slots, dropping terms below the bottom degree.
The $R_j$ commute among themselves, as do the $L_j$. The harmonic
space $\bigcap_j\ker L_j$ represents the quotient by
$\sum_j\operatorname{im}R_j$. Its orthogonal projection is denoted by
$\Pi$.

\begin{lemma}\label{tr:gap}
Work in total degrees $n\le U=o(a^2)$, counting the exterior letters.
Suppose the sum $\mathcal H$ of the caps satisfies
$\mathcal H\gtrsim a^2$. Suppose also that the positive slots have
common cap $H=O(a)$ and are symmetric in at most $r=O(1)$ groups.
The full slots may have arbitrary caps and symmetries preserving
the caps. The Koszul complex of the $R_j$ has no positive homology, and
\[
 \|(1-\Pi)v\|^2\le\frac{1}{\mathfrak g}\sum_j\|L_jv\|^2,
 \qquad \mathfrak g=\mathcal H-2U-rH .
\]
For $M$ symmetric slots of cap $H$ write $\mathfrak g_M$ for this
bound, taking $r=0$ or $1$. The harmonic character is $C_{M,H}$ for
full slots and $B_{M,H}$ for positive slots.
\end{lemma}

\begin{proof}
Count the exterior letters in the total degree. With exterior
multiplication $\varepsilon_i$ and contraction $\iota_i$ the boundary
$\partial=\sum_j R_j\iota_j$ has Laplacian
\[
 \partial\partial^*+\partial^*\partial
 =\sum_j R_jL_j+\sum_{i,j}[L_i,R_j]\varepsilon_i\iota_j .
\]
In exterior degree $s$ and total degree $n$, the second sum is
\[
 s(\mathcal H-n+s)-\Omega_{\rm all}+H\Omega_{\rm lin},
 \qquad
 \Omega_J=\sum_{i,j}E^J_{ji}\varepsilon_i\iota_j .
\]
Here $E^J_{ji}$ sums $x_j\partial_{x_i}$ on the indicated slots.
The last term concerns just the positive slots currently of
degree one. On each such slot the discarded product $R_jL_i$ equals
$Hx_j\partial_{x_i}$ before truncation, which explains the plus sign.

On a type $\rho$ in $J$ tensored with $\bigwedge^s X$, Pieri's rule
adds a vertical strip in rows $i_1<\cdots<i_s$. The eigenvalue of
$\Omega_J$ is $\sum_{d=1}^s(\rho_{i_d}+d-i_d)$. Indeed, twice this
operator is the joint quadratic Casimir less the two individual ones.
On a highest vector of weight $\rho$, moving the raising operators
to the right in $\sum E_{ij}E_{ji}$ gives
$\sum_i\rho_i(\rho_i+\dim X+1-2i)$.
Thus $\Omega_{\rm all}\le sU$. At fixed ordered slot degrees the
linear positive slots are symmetric in at most $r$ groups, so their
types have height at most $r$. Then $i_d\le r+d$ and
$\Omega_{\rm lin}\ge-rs$. Adding these bounds as quadratic forms
gives a lower bound $s\mathfrak g$ for the Laplacian.

This proves vanishing for $s>0$, also for the adjoint cochain complex.
In exterior degree zero, $\partial^*$ carries each positive eigenvector
to a nonzero eigenvector of the same eigenvalue in degree one.
This proves the projection bound. The Euler character is the raw
character times $E(X)$, giving the last assertion.
\end{proof}

We shall use the one-slot estimate
\begin{equation}\label{tr:lower}
 \sum_j\|L_jv\|^2\le i(H-i+1)\|v\|^2
 \le \tfrac14(H+1)^2\|v\|^2
\end{equation}
at degree $i$. The first inequality is equality unless the bottom
cuts off the lowering.

\subsection{Slots without the first letter}

Write $X=x+Y$, distinguishing the first letter $x$ of the tail
alphabet. The original leading row has already been removed in
\eqref{eq:restore}. We call the exponents of $x$ and the total degree in $Y$
the horizontal and transverse degrees. In a positive slot, call a term
\emph{pure} if its horizontal degree is zero. Let $R_{M,H}^{\ge k}$ be
the character of the harmonic subspace supported on terms having at
least $k$ pure slots. Here and in the next lemma $M,H\asymp a$.

\begin{lemma}\label{tr:pure}
For $0\le k\le M$ with $M-k\gtrsim a$,
\[
 B_{M,H}=R_{M,H}^{\ge k}
   +\sum_{j=0}^{k-1}x^{M-j}h_j[P_H(Y)]\,C_{M-j,H-1}(X).
\]
Increasing the cut $k$ decomposes the remainder further.
\end{lemma}

\begin{proof}
Let $V_0$ be the pure subspace of the positive slot $V$.
The span $W$ of terms with at least $k$ pure slots is preserved by
lowering. Multiplication gives a surjection of cochain complexes
on coefficients
\[
 \Sym^k V_0\otimes\Sym^{M-k}V\longrightarrow W.
\]
Filter its source by degree at most $i$ on the first factor. On the
associated graded the coboundary acts on the second factor and
exterior letters alone. Thus the source has no positive cohomology
by Lemma~\ref{tr:gap} and the long exact sequences of the filtration.

In the kernel first use only the $Y$ lowerings. For each multiset of
horizontal degrees the surjection splits for these operators by
averaging over all choices of $k$ of the pure slots. The source at
this multiset is again acyclic in positive degrees. Indeed, stripping
$x^j$ for $j>0$ leaves a full slot of cap $H-j$, while the pure slots
have cap $H$ in at most two symmetric groups. The cap sum is at least
$MH-U$. The split kernel therefore has no positive $Y$ cohomology.
Restoring the exterior direction $x$ gives this complex as quotient
and its shift by one as subcomplex. Hence the kernel has no cohomology
in degrees $\ge2$. The long exact sequence now gives vanishing in
every positive degree on $W$.

Its Euler character is consequently $R_{M,H}^{\ge k}$. Subtract it
from $B_{M,H}$, using $x(1+P_{H-1}(X))$ for each nonpure slot.
\end{proof}

\begin{lemma}\label{tr:top}
For either bottom, the harmonic piece of maximum slot degree $i$,
modulo lower maxima, embeds in the tensor product of
$\bigoplus_{f=0}^i x^{i-f}\Sym^fY$ with the harmonic on the remaining
$M-1$ slots. From at least $k$ pure slots at least $k-1$ remain.
For $M'\ge M$ and $H'\ge H$ we have
\[
 C_{M,H}\preceq C_{M',H'},\qquad
 x^{M'-M}R_{M,H}^{\ge k}\preceq R_{M',H'}^{\ge k}.
\]
\end{lemma}

\begin{proof}
Take the degree-$i$ component at a specified slot. By symmetry its
kernel consists of terms of smaller maximum. A lowering there could
contribute to this component only from degree $i+1$, so the remaining
slots are harmonic. Increasing the cap multiplies each slot by a power
of $P$ and intertwines lowerings. In the symmetric algebra of slots,
multiply by the empty slot in the full case and by the linear horizontal
slot in the positive case. Both generators are killed by all lowerings.
\end{proof}

\subsection{Filling the empty slots}

\begin{lemma}\label{tr:slots}
If $L,\ell,h\asymp a$ and $r=L-\ell\ge h$, then
$h_L C_{\ell,h}\preceq B_{L,h+1}$.
\end{lemma}

\begin{proof}
Use the quotient by the diagonal raisings. In the basis with
homogenizer $P^{h-i}/(h-i)!$, raising is truncated multiplication.
One can distinguish a slot in this quotient, since taking invariants
commutes with passing to the quotient by averaging preimages.

Represent $h_L$ by a separate list $y$. Transfer one letter to each
of the $\ell$ full slots $w$ by $D_w=w\cdot\partial_y$, changing its
bottom and cap to $1,h+1$. This intertwines the raisings even at the
old top. Filter the Koszul chain complex by degree at least $i$ in
the chosen slot. On the associated graded the differential uses only
the other slots, symmetric separately on treated and untreated sets.
They still have cap sum $\gtrsim a^2$. Lemma~\ref{tr:gap} and the long
exact sequences therefore identify the graded pieces of the quotient
with the degree-$i$ slot tensored with the quotient on the other slots.
On such a piece, with donor degree $d$, the transfer to degree $i+1$
is injective by $[D_w^*,D_w]=d-i>0$ in the two lists, since
$d\ge r+1>h\ge i$. The commuting transfers preserve symmetry among
the treated slots at each step. Thus the product is injective with
$r$ letters left in the donor.

To obtain full symmetry, choose equivariant representatives of the
initial quotient. Extend each symmetric polynomial from $\ell$ to $L$
slots by placing its part supported on exactly $j$ specified slots
once on each $j$-subset, for all $j$. This linear extension need not
respect products. Setting the last $r$ slots to zero recovers the
representative. Transfer once to each of the $L$ slots.
In the target quotient take degree one on each of the last $r$ slots.
This kills raisings there, so the result is well defined modulo the
raisings on the first $\ell$ slots. The last $r$ slots had to be empty
before transfer. Evaluating them all at $y$ now gives $r!$ times the
injective product above by polarization.
\end{proof}

\section{Redistribution of degrees}\label{tr:redistribute}

We will replace a row of large transverse degree by a shorter row,
putting the remaining letters into two slots. When the slots carry
very few letters, a simpler operation moves horizontal degree into
one slot. Both estimates compare multiplicities by summing squared
norms over the choices of the receiving slots.

Write $\mathcal V_M$ for either harmonic, $B_{M,H}$ or $C_{M,H}$,
using the same cap and bottom when $M$ changes. In this section
\[
 a/4\le M\le4a,\qquad H\asymp a,\qquad H/M\le10^{-3}.
\]
Write $\langle F\rangle=[x^q s_\tau(Y)]F$ with $t=|\tau|=o(a^2/\log^2 a)$
and $U=q+t=o(a^2)$. The auxiliary character $A$ may be any homogeneous
character in $x,Y$, polynomial in $Y$ and Laurent in $x$, with finite
multiplicities through transverse degree $t$. All harmonic degrees
used below are $o(a^2)$. We use their common upper bound in
Lemma~\ref{tr:gap}, so $\mathfrak g_{M-j}\sim MH$ for bounded $j$.

\subsection{Splitting and creation}\label{tr:split}

For fixed bidegree $(i,e)$ we identify a slot with $\Sym^e Y$ by
using the unit vector $P^{H-i}x^{i-e}/\sqrt{(H-i)!(i-e)!}$ in
the other variables. A change in horizontal degree uses this isometry.

On a symmetric tensor separate its first slot, multiplying by $\sqrt M$,
and project that slot onto bidegree $d=(i,e)$, of total degree $i$ and
transverse degree $e$. Write $T_d$ for this operation, $T_d^*$ for
creation and $n_d$ for the number of slots of bidegree $d$, acting
diagonally before harmonic projection. Thus $n_i=\sum_e n_{i,e}$
counts degree $i$. By symmetry,
\[
 T_d^*T_d=n_d,\qquad T_dT_d^*\le1+n_d
\]
with the second occupation on the remaining slots. In fact, on
occupation $m$ the latter operator is $m+1$ times symmetrization
within that group, so creation is isometric at occupation zero.
The same identities hold for cuts by total degree. For two ordered
slots the normalization is $\sqrt{M(M-1)}$. The reverse bound is
$(1+n_d)(2+n_{d'})$, improved to $(1+n_d)(1+n_{d'})$ if $d\ne d'$.
In that case the squared splitting operator on the original space is
$n_dn_{d'}$.

We use these inequalities by compression. In particular we sum
occupations \emph{before} taking operator norms. If equivariant maps
$T$ between two families of spaces satisfy
$\sum T^*T\ge b\,1$ at each source and $\sum TT^*\le c\,1$ at each
target, tracing on the tested multiplicity spaces gives
\begin{equation}\label{tr:trace}
 b\sum_{\rm sources}\dim_{\rm test}
 \le c\sum_{\rm targets}\dim_{\rm test}.
\end{equation}
Here $\dim_{\rm test}$ is the multiplicity $\langle F\rangle$ for
the subgroup acting separately on $x$ and $Y$. All maps may be tensored with the identity on $A$. An isometry
on the separated factors preserves a bound on their common residual
space, since its range projection is bounded by the identity.

\subsection{Moving horizontal degree}

\begin{lemma}\label{tr:row}
Let $I$ be an interval of length $\gtrsim a$ with $R-v\asymp a$
for $v\in I$, and exclude $o(a)$ integers from $I$. Suppose the
degree of $\mathcal V_M$ in the test $\langle x^u A\mathcal V_M\rangle$ is at most
$S_*=\eta a^2/\log^2 a+O(a)$ throughout the range from $I$ to $R$.
For $\eta>0$ sufficiently small in terms of the interval and cap
bounds,
\[
 \langle x^R A\mathcal V_M\rangle\le a^{-300}
      \sum_{v\in I\ {\rm allowed}}\langle x^v A\mathcal V_M\rangle.
\]
\end{lemma}

\begin{proof}
Take $r=\lceil600\log a\rceil$ steps. Start with $\{R\}$ and use
$r$ intervals of width $c a/r$ centered at equally spaced points
ending in the middle half of $I$. Choose the last interval first by
packing that half with disjoint intervals of this width. One retains
at least three quarters of its integers. For small fixed $c>0$ each
step has $D\asymp a/r$ destinations $v$ and displacements
$z=u-v\asymp a/r$ from every current $u$.

Split off a slot $(i,e)$ with $i\le\gamma a<H/3$ for fixed
$\gamma>0$, then project the remaining slots to their harmonic.
On a unit input the sum of squared norms before projection is at
least $M-S_*/(\gamma a)$. The loss is at most
$M(H+1)^2/(4\mathfrak g_{M-1})$. Indeed, before the cut the residual
lowering equals the negative of the selected lowering by harmonicity.
Drop the cut after this substitution and apply \eqref{tr:lower}.
Thus at least $M/2$ remains.

For each $v$ reinsert the separated slot at $(p,e)=(i+z,e)$, by
the isometric identification of the two transverse factors. This
preserves the horizontal degree since $p+v=i+u$. Project the output
to its harmonic. For fixed $i,e$ the new totals $p$ are distinct,
and both $p$ and $p-1$ are $\gtrsim a/r$. Hence the sum of occupations
at either list of totals on the common residual is bounded by
$B=O(S_*r/a)$. Relative to the squared norm after the first projection,
creation gives at least $D-B$ by counting only vacant bidegrees. In
lowering the result, the residual contributes zero. Creating the
lowered slot costs at most $1+n_{p-1}$ in squared norm. Thus the
second projection loses at most
\[
 \frac{(H+1)^2}{4\mathfrak g_M}(D+B)
\]
in the same units. Since $B/D=O(r^2/a+\eta r^2/\log^2a)$, for small
enough $\eta$ this leaves at least $D/2$.

Conversely, at fixed $v,p,e$ each $i$ determines $u=v+p-i$. Sum
$1+n_{i,e}$ on the common residual before compression to get $O(a)$.
Dropping the residual projection after summing costs at most
$O(a)n_{p,e}$ on the output. Summing over $p,e$ gives $O(aB)$.
Against the forward bound $\gtrsim MD$ the trace ratio is
$O(B/D)\le1/2$ on decreasing $\eta$. Iterating on the sums over
successive intervals gives $2^{-r}\le a^{-300}$.
\end{proof}

\begin{lemma}\label{tr:insert}
Let $0\le e\le H/100$ and let $\mathcal P$ be a set of $\gtrsim a$
integers in $[0.09H,H]$. Then
\[
 \langle A x^{-e}h_e(Y)\mathcal V_M\rangle\le
 \sum_{P\in\mathcal P}\langle A x^{-P}\mathcal V_{M+1}\rangle.
\]
\end{lemma}
\begin{proof}
Create a slot $(P,e)$ and project. The same calculation on the common
input gives at least $|\mathcal P|-o(a)$ before projection and loss at
most $(H+1)^2(|\mathcal P|+o(a))/(4\mathfrak g_{M+1})$ on unit
vectors. Indeed, occupations at the totals $P$ or $P-1$ sum to
$o(a^2)/H=o(a)$. The maps are jointly injective.
\end{proof}

\subsection{Moving transverse degree}

For an integer $E\ge0$ put $m_E=x^{-E}h_E(Y)$ and call it a mark.
The low degree $S=U-\deg A$ is unchanged by marks. In the next
two lemmas suppose that, for a fixed $\eta>0$,
\[
 \eta a^2/\log^2a\le S\le U .
\]
Fix $\epsilon>0$.

\begin{lemma}\label{tr:marks}
Let $J$ be a closed interval of positive length inside $(0,\epsilon)$
and let $|\mathcal F|=o(a)$. For each fixed $b>0$,
\[
 \sum_{E\ge\epsilon a}\langle A m_E\mathcal V_M\rangle
 \le O_b(a^{-b})\!
   \sum_{\substack{E'/a\in J\\ E'\notin\mathcal F}}
           \langle A m_{E'}\mathcal V_M\rangle.
\]
Each direct summand of $A$ may use its own forbidden set, provided
the $o(a)$ bound is uniform.
\end{lemma}

\begin{lemma}\label{tr:pair}
Sum over $2\le E\le\epsilon a$ and either $F=0$ throughout or
$1\le F\le\epsilon a$, $F\ne E$. Then
\[
 \sum_{E,F}\langle A m_E m_F\mathcal V_M\rangle
 \le 2\sum_{E,F}\sum_{i=4\max(E,F)}^H\sum_{f=0}^i
 \langle A m_E m_F\,x^{i-f}h_f(Y)\mathcal V_{M-1}\rangle .
\]
\end{lemma}

\begin{proof}[Proof of Lemmas~\ref{tr:marks} and~\ref{tr:pair}]
In the second lemma, filter by maximum slot degree.
Lemma~\ref{tr:top} bounds all pieces of maximum at least
$4\max(E,F)$ by the right side without the factor two. We will
bound the remaining subspaces, summed over the indicated pairs,
by $o(1)$ times the entire left side. In the first lemma we use
the same operation repeatedly. Its key feature is that we can vary
the two slot totals as well as their transverse degrees.

Put $W=\min(S/a,a/\log a)$ and $\alpha=10^{-7}$. Then
$W\gtrsim a/\log^2a$, $t=o(S)$ and
\[
 M W+M^2=o(W^3),\qquad t/(MW)=o(1).
\]
Denote the mark to be reduced by $E$, temporarily interchanging the
two names in the second lemma if necessary to reduce the larger one.
Take integer triples
\[
 \alpha W\le z_1,z_2\le5\alpha W,\qquad
 6\alpha W\le\Delta\le8\alpha W,\qquad E'=E-z_1-z_2.
\]
In the first application keep both $E,E'$ above a fixed positive
multiple of $a$. In the second, every slot has total $<4E$ on
the remaining subspace, so $E>S/(4M)\ge W/16$ if this subspace
is nonzero. In both cases $E'>E/2$ eventually. We can forbid
collision with the unchanged mark at a cost of $O(W^2)$ triples.
At each initial mark or pair of marks we may use any $\gtrsim W^3$
eligible triples chosen independently of the slot degrees.

\smallskip\noindent
\emph{Choosing two slots.}
Split off ordered bidegrees $(i_j,e_j)$, $j=1,2$, writing
$y_j=i_j-e_j$. Keep
\[
 y_1>20\alpha W,\qquad i_2\le H/2,\qquad e_1,e_2\le E/4,
\]
and weight each squared norm by $(y_1-20\alpha W)_+$.
On each ordered stratum the horizontal sum is at least $S-t$.
The condition $e_1\le E/4$ costs at most $4Ht/E=o(S)$ for a
mark of order at least $a$, and at most $16t=o(S)$ in the second
application since $i_1<4E$. Subtracting $20\alpha W$ costs at most
$80\alpha S$. All but $o(a)$ second slots qualify since
$S/H,t/E=o(a)$. Thus the raw sum on a unit input is at least $MS/2$.

Project the residual slots to their harmonic. Before the cuts move
each residual lowering onto the two split slots and bound the squared
norm of their sum by twice the sum of squares. At each coordinate a
lowered bidegree has a unique predecessor in the slot being lowered,
and the weight cannot increase. Thus \eqref{tr:lower} and the sum
of first-slot weights, at most $S$, bound the loss by
$(H+1)^2MS/\mathfrak g_{M-2}$. We retain $\gtrsim MS$.

\smallskip\noindent
\emph{Reinsertion.}
For fixed old bidegrees apply two isometric Pieri inclusions on $Y$,
\[
 h_E h_{e_1}h_{e_2}\preceq
 h_{E'}h_{e_1+z_1}h_{e_2+z_2},
\]
possible since $E'>e_1,e_2$. Reinsert at
\[
 (p_1,f_1)=(i_1-\Delta,e_1+z_1),\qquad
 (p_2,f_2)=(i_2+\Delta,e_2+z_2).
\]
The first horizontal degree stays positive, the second increases,
and $W=o(a)$ keeps the second total below the cap. The change of
the scalar from $x^{-E}$ to $x^{-E'}$ restores the lost horizontal
degree. Discard $|p_1-p_2|\le2$, removing $O(W^2)$ triples.

Let $D\gtrsim W^3$ triples remain. One new bidegree determines
$\Delta$ and its $z_j$, while the ordered pair determines all three
parameters. Thus on the common residual, summing either new occupation
over triples costs $O(MW)$ and summing their product costs $O(M^2)$.
This holds also after a specified horizontal or transverse lowering
of one new slot. Counting only pairs of vacant bidegrees gives
a squared norm sum at least $D-O(MW)$ per unit of squared norm
before creation. In lowering after creation only the two new slots
contribute. If the lowered bidegree is $d$ and the other $d'$,
their totals are still distinct. Hence the squared creation cost is
bounded by $(1+n_d)(1+n_{d'})$. Summing and applying
\eqref{tr:lower} gives a projection loss at most
\[
 \frac{8(H+1)^2}{\mathfrak g_M}
 \bigl(D+O(MW+M^2)\bigr).
\]
The constant allows for either slot, either kind of lowering and
the squared norm of a sum. Since $H/M\le10^{-3}$, combining the two
steps gives a forward bound $\gtrsim MSW^3$.

\smallskip\noindent
\emph{Counting preimages.}
Fix the final marks and the two ordered new bidegrees. Apart from
the choice of the changed mark, a triple determines the old state.
Conversely an old bidegree fixes $\Delta$ and its $z_j$, and an old
pair fixes the triple. Thus the sum of the reverse splitting bounds
$(1+n_{i_1,e_1})(2+n_{i_2,e_2})$ on the common residual is
$O(W^3+MW+M^2)=O(W^3)$. This bound passes through the external
isometries by dropping their range projections. Compress to the
residual harmonic and use the upper bound $p_1+8\alpha W$ on the
weight. Dropping the residual projection now costs the product of
the two new occupations on the output. Since $f_2\ge\alpha W$,
summing costs at most
\[
 O(W^3)\left(\sum_{p,f}(p+8\alpha W)n_{p,f}\right)
        \left(\sum_{p,f:\,f\ge\alpha W}n_{p,f}\right)
 \le O(W^3 S t/W)
\]
before output compression. The trace ratio is $O(t/(MW))=o(1)$.
In Lemma~\ref{tr:pair} every new pair remains in the summation
range. Absorbing the contribution of the remaining subspaces proves
that lemma.

\smallskip\noindent
\emph{Iteration for one mark.}
Choose an interval of width $\alpha W$ in $aJ$ retaining at least
nine tenths of its integers by averaging over disjoint intervals.
Number this interval zero and extend by consecutive intervals of
the same width above it, using half-open endpoints. Move from index
$i\ge8$ to $i-4$, and from indices four through seven to zero.
Displacements between $3\alpha W$ and $8\alpha W$ allow
$\gtrsim W$ decompositions as $z_1+z_2$ for each permitted destination,
and independently $\gtrsim W$ choices of $\Delta$. Thus each step
has the required number of triples. Every initial interval meeting
$[\epsilon a,\infty)$ requires $\gtrsim a/W\gtrsim\log a$ steps.
At most four intervals have any one step count. Summing the resulting
geometric series with ratio $o(1)$ proves Lemma~\ref{tr:marks}.
\end{proof}
\section{Centered high degrees}\label{su:section}

In comparing $B_{N,a}$ with $I_N$, it is useful to allow some slots
arbitrarily many transverse letters. We first estimate the error this
introduces. We shall need a bound relative to a particular part of the
multiplicity, which can be much smaller than the whole.

Throughout this section $a\to\infty$, $a<N\le 2a$,
$\beta=(q,\tau)$ is a partition, $t=|\tau|$, and
\begin{equation}\label{su:range}
 U=q+t=o(a^2),\qquad q\ge c_q a^2/\log^2a,\qquad
 c_*a\le t=o(a^2/\log^2a)
\end{equation}
for fixed $c_q,c_*>0$. Thus $t=o(q)$. Write $Q=q/a$. With the
fixed integer $K\ge1800$ of the stopping rule, choose
\[
 0<\delta<\min\{10^{-7}/K,c_*/1000\},\qquad 0<\epsilon<\delta/10^5 .
\]
Set $h=\lfloor\delta a\rfloor$, $H=h+1$ and $k=\lfloor h/4\rfloor$.
For $X=x+Y$ put $Z=Y/x$, $S(Z)=\sum_{e\ge0}h_e(Z)$, and recall
$\langle G\rangle=[x^qs_\tau(Y)]G$. All series in $Y$ may be
truncated above degree $t$.

\subsection{The comparison}
Group the slots of $B_{N,a}$ by their degrees above $H$, before
multiplying by $E(X)$. Call their multiset $\rho$ the high profile.
A slot's \emph{label} is its total degree and its \emph{size} is
its transverse degree.
With $n_d$ occurrences of $d$, put
\[
 u=\sum_d n_d,\qquad A=\sum_d d n_d,\qquad L=N-u,\qquad w=U-A .
\]
Only $A\le U$ contributes. Thus $u=O_\delta(Q)=o(a)$. We have
\[
 [s_\beta]B_{N,a}=\sum_\rho b_\rho,\qquad
 b_\rho=[s_\beta] B_{L,H}(X)\prod_{d=H+1}^a h_{n_d}[h_d(X)] .
\]
Call a profile large if its maximum exceeds $4h$ and $u\ge2$,
or exceeds $8h$ and $u=1$. Call all other profiles small, including the empty profile.
For large profiles set $J_\rho=x^A\bar F_\rho B_{L,H}(X)$, where
\[
 F_\rho=\prod_d h_{n_d}[S(Z)],\qquad
 \bar F_\rho=F_\rho/S(Z) .
\]
Write $J=\sum_{\rho\ {\rm large}}\langle J_\rho\rangle$.
In the decomposition of $B_{L,H}$ by pure slots
(Lemma~\ref{tr:pure}), the summand for $j$ pure slots all of size
one is $x^{L-j}h_j(Y)C_{L-j,h}$. Reserve everything in $J$ except
these summands for $j<k$. Thus the reserved multiplicity is
\[
 \mathcal M=J-\sum_{\rho\ {\rm large}}\ \sum_{0\le j<k}
 \big\langle x^{A+L-j}\bar F_\rho h_j(Y) C_{L-j,h}\big\rangle .
\]
Write $\mathcal M^+$ for the same quantity with the cut $k$
lowered to $3$ on profiles of maximum greater than $34h$.
We will also need terms with an extra transverse row of size $e$,
\[
 \mathcal T=\sum_{\rho\ {\rm large}}\ 
 \sum_{a/3\le m\le L-2}\ \sum_{e\ge\epsilon a}
 \big\langle x^{A+L-e}\bar F_\rho h_e(Y) C_{m,h}\big\rangle .
\]

\begin{proposition}\label{su:supply}
Under \eqref{su:range} we have $0\le\mathcal M\le\mathcal M^+\le J$
and, uniformly in $N$,
\begin{equation}\label{su:bound}
 0\le J-\sum_{\rho\ {\rm large}} b_\rho,\qquad
 J-\sum_{\rho\ {\rm large}} b_\rho+\mathcal T
       \le o(1)\mathcal M .
\end{equation}
\end{proposition}

In particular both errors vanish when $\mathcal M=0$.
Here is why the two cuts differ. For a maximum above $34h$ we
can count on only two vacant places for linear pure slots in the
comparison with $I_N$. From size three on we must combine letters.
Section~\ref{te:section} bounds the cost beyond small profiles by
$J-(2/5-o(1))\mathcal M^+$. The error in recovering the actual
multiplicity from $J$ is smaller than this saving even if the
reserved proportion tends to zero.
The proof uses the transverse transfer when $w$ is large.
When $w$ is small, many high slots are available and we can transfer
horizontal degree instead. In this second case and in the later
comparison with $I_N$ we need to find a transverse row of size at
least two.

\subsection{Detecting a row in the low slots}
In $C_{M,h}$, split off a slot of total degree $i$ and transverse
degree $e\ge2$, or an ordered pair of total degrees $i,j$ with
one transverse letter each. In the pair project the two letters onto
$\Sym^2Y$. Use the normalizations of \S\ref{tr:split} and project
the remaining slots to their harmonic. Denote these maps by
$B_{i,e}^{\circ}$ and $D_{i,j}^{\circ}$.

\begin{lemma}\label{su:test}
For $a/4\le M\le4a$, on transverse degree $t_0\ge c_*a/3$
and total degree at most $U$,
\begin{equation}\label{su:detect}
 \frac1a\sum_{2\le e\le i\le h}(e-1)\|B_{i,e}^{\circ}v\|^2
 +\frac1{a^2}\sum_{i,j}\|D_{i,j}^{\circ}v\|^2
 \ \gtrsim\ \|v\|^2 .
\end{equation}
\end{lemma}

\begin{proof}
Take $v$ of norm one and denote expectation in this vector by
$\mathbb E_v$. Before harmonic projection the first numerator is
$\mathbb E_v W$, where $W=\sum_{i,e}(e-1)_+ n_{i,e}$.
By Lemma~\ref{tr:gap} the loss is at most
\[
 \frac{(h+1)^2}{4\mathfrak g_{M-1}}\,\mathbb E_v W .
\]
Indeed, move the lowering to the chosen slot by harmonicity before
restricting its bidegree. For each lowering coordinate the output
bidegree determines the input bidegree and the weight cannot increase.
By \eqref{tr:lower} the squared lowering norms on one slot sum to at most $(h+1)^2/4$.
This proves the claim if $\mathbb E_v W\ge t_0/16$.

Otherwise the number $r$ of slots with a single transverse letter
satisfies $r\ge t_0-2W$, so $\mathbb E_v r\ge7t_0/8$. At fixed
slot bidegrees these letters are symmetric within at most $h$
groups, one for each total degree. Their types have height at most
$h$ by Pieri. Summing the symmetric projections over ordered pairs
gives $r(r-1)/2$ plus the sum of unordered transpositions. The
latter acts by the sum of contents, as also follows by subtracting
the individual tensor Casimirs from the joint one and dividing by two.
Each column of length $l$ contributes at least $-l(l-1)/2$.
Hence before residual projection the second numerator is at least
\[
 \tfrac12\big((7t_0/8)^2-(h+1)t_0\big)\ge .35t_0^2
\]
by Jensen's inequality. Move the lowering to the chosen pair as
before. Both slots must initially have positive transverse degree,
so there are at most $t_0^2$ ordered pairs on each stratum.
Bounding the square of the sum by twice the sum of squares gives a
loss at most $(h+1)^2t_0^2/\mathfrak g_{M-2}\le .1t_0^2$.
\end{proof}

\subsection{Removing the degree bounds}
We prove Proposition~\ref{su:supply}. In a high slot write a form
of degree $d$ as $x_i^d$ times a polynomial in $v_i=Y_i/x_i$
of degree at most $d$. First omit this last bound. The shear
$Y\mapsto Y+xz$ translates every $v_i$ by $z$ and acts on the
low harmonic, a module for the full linear group. Restriction to
$\bar v=u^{-1}\sum_i v_i=0$ identifies its joint invariants with
polynomials on the centered high variables tensored with that harmonic.
The inverse subtracts $\bar v$ from every $v_i$ and
$x_j\bar v$ from every low $Y_j$. The mean has algebra of
character $S(Z)$ and is fixed by all permutations of the slots.
Taking invariants within the degree groups gives exactly $J_\rho$.
This proves positivity of $\bar F_\rho$, hence the inequalities
for the reserved parts.

If a high degree occurs once we may instead set that variable to zero,
leaving the full product on the other slots. We call this slot the
origin. Setting one occurrence of a repeated degree to zero still
gives an injection into the remaining product, with its remaining
symmetries. We only use the inverse for singletons.

With the original degree bounds restored the shear invariants have tested
dimension $b_\rho$. Indeed in a Schur module of type $\mu$ their
character is $x^{\mu_1}s_{\mu_{>1}}(Y)$, since a highest vector for
the remaining letters in this kernel is highest for all letters.
Thus $b_\rho\le\langle J_\rho\rangle$.

Lower the bound from $t$ to $d$ one unit at a time on each
group with $d<t$. At a step from $e>d$ to $e-1$, taking degree
$e$ in one chosen variable detects the lost quotient by symmetry.
The leading coefficient is shear invariant on the remaining slots,
since the chosen derivative could contribute there only from
degree $e+1$. Set a second high variable to zero so the removed
pair includes a maximum. If $u=1$ instead take the top component
of a low slot at total degree $i\in[1,H]$ by Lemma~\ref{tr:top}.
The shear preserves this degree. Setting its $Y$-variables to zero
is injective by translation where its horizontal letter is nonzero,
hence by polynomial uniqueness. In this case replace $(A,L)$
by $(A+i,L-1)$. With $\sigma$ the untouched high multiset, each
loss is thus bounded by the test of
\begin{equation}\label{su:loss}
 x^{A-e}h_e(Y) F_\sigma B_{L,H},\qquad
 D=A-\sum_{d\in\sigma}d\in(5h,2a],\qquad e\ge h .
\end{equation}
Here $N-\#\sigma=L+2$. For a lone high slot $D>8h$.
For a term of $\mathcal T$, setting the variable at a maximum
$d_*$ to zero in the high factor alone gives instead the bound
\begin{equation}\label{su:extra}
 x^{A+L-e}h_e(Y) F_\sigma C_{m,h},\qquad
 \sum_{d\in\sigma}d=A-d_*,\qquad e\ge\epsilon a .
\end{equation}

\subsection{Large remaining degree}
Fix $0<\eta<c_q/10$, to be chosen small in the next subsection.
Suppose the original $w\ge w_0=\eta a^2/\log^2a$.
The low degree after the preceding changes and any pure split
below is at least $w_0-O(a)-t\ge w_0/2$. All low counts, even
after removing up to $k+3$ pure slots, lie between $a/4$ and
$4a$ for large $a$. Put $\theta=\epsilon/100$. In both
\eqref{su:loss} and \eqref{su:extra}, apply Lemma~\ref{tr:marks}
\emph{before} splitting the low harmonic. We may replace the sum over
$e$ by a sum over $e_1\in[8\theta a,9\theta a]$ at a cost
$O(a^{-B})$ for any fixed $B$. Where needed we apply it again to
a full harmonic to reach $e'\in[3\theta a,4\theta a]$.

We describe the summands of $\mathcal M$ that bound these new
terms. New labels lie in $[h+2,a]$,
are distinct and avoid all retained labels unless explicitly
reused. One singleton serves as origin. Every other new singleton
can carry any transverse size $f$, contributing $x^{-f}h_f(Y)$
besides its label power. Within a repeated label we use
\[
 h_n\Big[\sum_f h_f\Big]=\sum_{\sum m_f=n}\prod_f h_{m_f}[h_f],
 \qquad h_m[h_f]\preceq h_f h_{m-1}[h_f]\quad(m\ge1).
\]
Thus we can separate a size $f$ once, but we adjoin a size by
the reverse inclusion only when it was absent. The same rule applies
to pure slots. We can exclude occupied sizes from the intervals
for $e_1,e'$ on each summand, since each such size costs
$\gtrsim a$ transverse letters and $t=o(a^2)$.

We shall often split a prescribed sum $D'$ into two labels,
one above $4h$. For $5.25h\le D'\le2a-h/2$ the interval
$(4h,a]\cap[D'-a,D'-h-2]$ has length at least $.2h$
eventually. Excluding $o(a)$ labels for either entry and one
possible equality leaves a choice. Three labels near $D'/3$
work in the same way for $2a-3h\le D'\le2a+3h$. Without retained
labels we can also split $5h+3<D'\le13h$ by taking $h+2$
as the smaller entry.

\smallskip
\noindent\emph{The cap loss.}
In \eqref{su:loss} split $B_{L,H}$ at $k+2$ pure slots.
First take the remainder $R^{\ge k+2}_{L,H}$.
For $5.5h\le D\le 2a-2h$ take two labels of sum $D$, one
above $4h$, putting $e_1$ on the nonorigin slot. Above this
range separate a further low slot of bidegree $(i,f)$ by
Lemma~\ref{tr:top}. Three labels of sum $D+i$ now carry $e_1,f$
besides the origin and at least $k+1$ pure slots remain.
Below the range, two labels of sum $D$ still work if a retained
label exceeds $4h$, since both new labels may then be near $D/2$.
Otherwise the removed maximum was unique and the other removed
label is below $1.5h$. Restore the maximum as origin and put
$e_1$ on that other label, even if repeated, by excluding its
occupied sizes in the first transfer.

Now fix a pure multiset of length $j<k+2$, leaving $C_{L-j,h}$.
Except when $D<5.5h$ and $\sigma$ is empty, lower $e_1$
to $e'$ absent from the pure multiset and add it there. Take
$r=2$ new labels in the middle range of $D$, $r=3$ above
it and $r=1$ below it. Take $r-1$ successive top tests on the
full slots, of bidegrees $(i_l,f_l)$, and put the $f_l$ on the
nonorigin slots. The new low count is $L+2-r$, of which $j+1$
are pure and $L-j-r+1$ full. Comparing the old horizontal power
$A-e'+L-j+\sum_l(i_l-f_l)$ with the new one prescribes the sum
\[
                 D'=D+r-1+\sum_l i_l-e' .
\]
For $r=2,3$ this lies in the respective intervals just proved.
For $r=1$ the new label $D-e'$ exceeds $4h$, and we exclude
collisions in choosing $e'$. A retained label is present in this
case. The new term belongs to the reserve, refining its remainder
to the cut $k+3$ if necessary.

In the exception, the two removed labels were distinct.
If the pure part already lies in the reserve, restore the labels
with $e_1$ on the nonorigin slot. Otherwise we have $j<k$
linear pure slots. Enlarge the mark sum to $2\le e\le9\theta a$
and apply Lemma~\ref{tr:pair} to this whole sum. Its separated slot
$(i,f)$ has $i\ge4e$. Add the pure size $e$, leaving
$L-j-1$ full slots. Take two labels of sum $D+1+i-e>5h+3$,
putting $f$ on the nonorigin slot.

\smallskip
\noindent\emph{The extra row.}
In \eqref{su:extra} with $d_*\ge5.5h$, use two labels of sum
$d_*+2-e_1$. Put $e_1$ in a pure slot. The other $L-2$
low slots accommodate $C_{m,h}$ by empty insertion.

For $d_*<5.5h$ there is a retained label. At fixed $e_1$ first
sum over the retained size lists and enlarge to the full product
$F_\sigma$. We can bound its test, with the other factors of
\eqref{su:extra} unchanged, by twice the part where all these sizes
are below $\theta a$. Indeed, separate an offending size from
its group and apply Lemma~\ref{tr:marks} to its normalized row.
For each residual list lower it into
$[\theta a/3,\theta a/2]$, omitting the sizes already present.
The new size rejoins its group as a direct summand. For each output,
the group and inserted size recover the residual list. The lemma
already sums over the old mark. Its arbitrary power saving absorbs
these polynomially many choices, so the offending part is at most
$o(1)$ times the full test.

Separate one retained label $d_0$ of size $F<\theta a$ and set
$D=d_*+d_0\in(5h,11h)$. If $u\ge3$, lower $e_1$ to $e'$
and put the positive members of $e',F$ into pure slots. They
are distinct. With $j=1+\mathbf1_{F>0}$, the new origin has label
$D+j-1-e'-F>4h$. Avoid retained labels when choosing $e'$.
There remain $L+1-j\ge m$ full slots.

If $u=2$, enlarge to the full sum of distinct marks $e,F\le9\theta a$
with $e\ge2$, separating $F=0$ and $F>0$.
Lemma~\ref{tr:pair} gives a slot $(i,f)$ with
$i\ge4\max(e,F)$. Use the same pure assignment with $e$
in place of $e'$ and two labels of sum $D+i+j-e-F$, which
lies between $5h+3$ and $13h$. Give the nonorigin slot size
$f$. There are $L-j\ge m-1$ full slots, as required.

\smallskip
\noindent\emph{Counting preimages.}
Fix the resulting profile. Record the case, origin, old counts
$u,L,m,j$, removed and inserted labels with their assigned sizes,
the cap group and level or extra row, the possible lone-slot degree,
the marks before and after each transfer and the at most two full
slot bidegrees. This uses fewer than $50$ integers of size $O(a^2)$.
Deleting the inserted labels and restoring the removed ones
recovers the original profile. At a reused label delete the new
size $e_1$, and at a separated label restore $F$. A pure
multiset is recovered by deleting the added size, or was already
linear or empty in the exceptional applications of Lemma~\ref{tr:pair}.
All unrecorded size lists thus remain in distinct direct summands,
and a remainder is bounded as a whole. No path inside a transfer
is counted. Even allowing different presentations for different
origins, the factor $O(a^{100})$ is absorbed by choosing $B>101$.
This gives $o(1)\mathcal M$ for both errors with $w\ge w_0$.

\subsection{Small remaining degree}
Write $J_{\le z}$ for the part of $J$ with $w\le z$.
For $w\le w_0+2a$ we have
\[
 u\ge A/a\ge c_q a/(2\log^2a),\qquad 100t/h=o(a/\log^2a).
\]
First keep a maximum and set the variable at another slot of label
$d_0$ to zero, using the injection into the remaining product
even at a repeated degree. On each resulting size list at most
$100t/h$ slots have transverse size above $h/100$. We can thus
choose any fixed number of other slots of size at most $h/100$.

We use Lemma~\ref{tr:row} to replace a factor $x^R$ by $x^T$,
summed over the indicated interval at cost $a^{-300}$. All
displacements and interval lengths below are bounded above and
below by positive multiples of $a$. The low degree remains at
most $w_0+O(a)$, so choose $\eta$ small enough for these finitely
many margins. When inserting size $e_i\le h/100$ at low total
$P_i$, Lemma~\ref{tr:insert} absorbs $x^{-e_i}h_{e_i}(Y)$
at the expense of $P_i$ from $T$.

We prove in turn
\begin{equation}\label{su:small}
 J_{\le w_0}\le o(1)J_{\le w_0+2a},\qquad
 J_{\le w_0+2a}\le(1+o(1))\mathcal M .
\end{equation}
For the first bound select $d_1$ of small size $e_1$.
Transfer $R=d_0+d_1$ to $T\in[1.45h,1.55h]$. Insert $e_1$
into $B_{L,H}$ at $P_1\in[.25h,.35h]$, avoiding retained labels
as values of $T-P_1$. This leaves a new origin $T-P_1$ in
$[1.1h,1.3h]$, and $L+1$ low slots of degree sum
$w+d_0+d_1-(T-P_1)\le w_0+2a$.

For the second bound only the terms outside the reserve need
attention. They have low factor $x^{L-j}h_j(Y) C_{L-j,h}$
with $j<k$. Split by transverse degrees. Either the full slots
or the remaining high slots carry at least
$(t-j)/2\ge c_*a/3$ transverse letters.

\emph{Full slots.} Select $d_1,e_1$ as above. By
Lemma~\ref{su:test} the tests deleting $r=1,2$ full slots of
total $I$ and exposing $h_f(Y)$, $2\le f\le h$, are jointly
injective. Put $f$ in a pure slot alongside the $j$ linear
ones. Transfer $R=d_0+d_1+I-f\ge2h+4$ to the same interval
and insert $e_1$ as before. With $L+1$ low slots and $j+1$
pure, the shift $x^{L-j}$ is unchanged. One insertion and
$r-1$ empty slots restore the full count.

\emph{High slots.} Since $u=o(a)$, some label $d_2$ has
size $e\ge2$. If $e\le k$, make it a pure size. Transfer
$R=d_0+d_2-e$ to a new origin in $[1.1h,1.3h]$, avoiding
retained labels. If no label above $4h$ remains, instead use
$[4.25h,4.5h]$, possible since then $d_2>4h$ and
$R\ge4.75h$. The full count is unchanged.

If $e>k$, select a further small size $e_1$ at $d_1$, keeping
a maximum above $4h$ if one remains. For $j=0$ use
$h_e h_{e_1}\preceq h_k h_{e+e_1-k}$ and make $k$ pure.
For $j>0$ use $h_e h_j\preceq h_k h_{e+j-k}$ and make $k$
and any positive $e_1$ pure. Both inclusions follow from Pieri.
Let $F,j'$ be the sum and count of the new pure sizes.
They are distinct, with $j'\le j+1$, so $L+1-j'$ full slots
suffice. Give one of two new labels size $e+e_1+j-F$.
Subtracting the low shift $L+1-j'$ and accounting for this
size leaves
\[
 R=d_0+d_1+d_2-F+j'-1 .
\]
If a retained label exceeds $4h$, then $R\ge2.7h$.
Take $T\in[2.25h,2.45h]$ and split it into two new labels.
Otherwise $d_2>4h$, so $R\ge5.7h$. Use $T\in[5.25h,5.45h]$
and take one label above $4h$.

\emph{Extra row.} For $\mathcal T$ start again at $d_0$,
retaining a maximum. Choose $d_1,d_2$ of small sizes $e_1,e_2$.
Split $h_e\preceq h_2 h_{e-2}$, making $2$ pure and placing
$e-2$ on a new high slot. Transfer $R=d_0+d_1+d_2-2$ to
$[2.5h,2.6h]$ and insert $e_1,e_2$ successively at
$P_1,P_2\in[.1h,.15h]$. The two new labels, including the origin,
have sum $T-P_1-P_2\in[2.2h,2.4h]$. The new low count $L+1$
leaves $L\ge m+2$ full slots. The shift remains $x^L$.

In each comparison record up to three deleted and two new labels,
the selected sizes, $L,m,j,j',F$, any deleted low bidegrees, the
inserted totals and $T$. Even naming the selected occurrences
takes fewer than $30$ integers of size $O(a^2)$. As before,
these data recover the old high groups and the unselected size
lists stay in direct summands. Thus $O(a^{60})$ suffices in each
comparison before the factor $a^{-300}$. This proves
\eqref{su:small} and bounds the remaining extra rows by
$o(1)\mathcal M$. The cap loss here is at most $J_{\le w_0}$.
This finishes the proof of Proposition~\ref{su:supply}.

\subsection{Counting a marked row at a fixed profile}\label{su:reverse}
We now prepare the comparison with $I_N$ after the permitted
exchanges at the first stop. Separate one $h_N$ from its symmetric
group. For any remaining character $G$ genuine in the degree tested,
Pieri and branching give
\[
 [s_\beta]h_N G\le [x^{q-N}s_\tau(Y)] G(x+Y).
\]
Indeed, if $\beta/\nu$ is horizontal then so is $\nu/\tau$.
We may therefore enlarge a high factor $h_i(X)$ to $x^i S(Z)$,
even within symmetric powers. Its total degree stays $i$, so this
does not enlarge the required range of low degrees.

The following count will be used when at least two new singleton
labels are available. Suppose there are $j=0,1,2$ linear pure
slots, of character $h_j(Y)$, and either the full low harmonic
or the formal high product carries $t_0\ge c_*a/3$ transverse
letters. A separated row $h_e(Y)$, with its factor $x^{-e}$, gives the mark $m_e$. In the low case
use \eqref{su:detect}, writing $r=1,2$ for the number deleted and
$e=2$ for a pair. In the high case $r=0$. On each size list
select a group $i$ and a size $e\ge2$ with probability proportional
to
\[
 n_{i,e}w_e,\qquad w_e=\min(e-1,h-1),
\]
where $n_{i,e}$ counts occurrences. The weights sum to at least
$\min(t_0-\#\{\text{high slots}\},h-1)\gtrsim a$.
Separate that size once. Given the residual list and $i,e$, the
old list is recovered by adjoining the occurrence. The probability
is $O((1+n'_i)w_e/a)$, where $n'_i$ is the retained group count.
Use $n'_i=0$ for an individually ordered slot.

Use the first new singleton as origin. By Pieri split
$h_e\preceq h_f h_{e-f}$ uniformly over
$2\le f\le\min(h,e)$, excluding $f=j$. Make $f$ and any
positive $j$ pure sizes and put $e-f$ on the second singleton.
In particular we can replace two linear pure slots by a single
slot of size two since $h_2[h_1(Y)]=h_1[h_2(Y)]$.
There are at least $w_e/2$ choices except at $e=j=2$, when we
use one pure slot of size two and put the other row of size two
on the second singleton.
In every case the new pure count $j'\le j+1$ is at most two.
If $f'$ is the sum of the new pure sizes, the second singleton
carries $j+e-f'$.

\smallskip
\noindent\emph{Trace bound at a fixed output.}
Fix a resulting large profile $\rho'$ with $u'$ slots of total
$A'$, $L'=N-u'$, and fix the resulting pure multiset $\omega$.
Keep the old $j$ fixed in each count. For instance, $\omega=\{2\}$
arises both from $j=0$, $f=2$ and from the exception $j=e=2$.
The relevant summand of $\mathcal M^+$ is the test of
\[
 x^{A'+L'-j'}\bar F_{\rho'}
       \prod_f h_{m_f(\omega)}[h_f(Y)]\, C_{L'-j',h}.
\]
We explain how to sum over deletion indices without a factor equal
to their number. For low deletion with total degrees
$\mathbf i=i$ or $(i,l)$, let $P_{\mathbf i}$ be the
compression of $1+n_i$ or $(1+n_i)(2+n_l)$ to the remaining
harmonic, using total-degree occupations. Embed this harmonic by
empty insertion and polar decomposition into the full factor above.
Whenever its slot count is common use one isometry $J_*$ on the
whole graded space. Then
\begin{equation}\label{su:trace}
    \sum_{\mathbf i}J_*P_{\mathbf i}J_*^*\le O(a^r)\,1 ,
\end{equation}
since on $m$ full slots the uncompressed sums over all degrees are
$h+1+m$ for a single deletion and $(h+1+m)(2h+2+m)$ for a pair.

After the pure choice, let $p_{\rm hist}$ be the probability of a particular
choice of new labels and any intervening relabelings. Averaging
the squared maps preserves \eqref{su:detect}, since after deletion
we use isometries on the separated factors and $J_*$ on the rest.
By the reverse estimate of \S\ref{tr:split}, the contribution to the
trace on the resulting multiplicity is bounded by the trace of
\[
 \frac{O(p_{\rm hist})}{a^r}\,(J_*P_{\mathbf i}J_*^*)\otimes P_{\rm ext},
\]
where $P_{\rm ext}$ projects onto the assigned external summand.
Indeed, the number of pure choices absorbs the weight $e-1$
for a single low slot. Input restrictions can be dropped in this
upper bound.

At fixed relabeling, new labels, $j,\omega$ and deletion indices, different
$e$ give orthogonal summands by the second singleton size.
The untouched size lists also occupy separate summands. Thus one
may take the largest $p_{\rm hist}$ over these alternatives, then drop the
external projection. For each choice of origin identify the external module unitarily
with a single copy by a graded compact-group intertwiner. Within one
presentation take the size summands orthogonally. We drop their
projections before summing over relabelings, so we need no orthogonality
between different origins. The residual isometry stays fixed.
Suppose that at each fixed $\mathbf i$ the sum of these maxima
over the remaining choices is bounded by $D_*$. Then
\eqref{tr:trace} and \eqref{su:trace} give a cost $O(D_*)$ times the resulting multiplicity. For high
deletion the corresponding bound per choice is
$O(p_{\rm hist}(1+n'_i)/a)$ times that multiplicity, since the pure choices
absorb $w_e$. The same conclusion follows if the $n'_i$ admit a
common upper bound sequence of sum $O(a)$ over $O(a)$ indices.
Both estimates may be applied separately at fixed inverse
relabelings before summing their probability bounds.
\section{The comparison at a terminal pair}\label{te:section}

The first stop separates a single exposed slot from all configurations
with two or more. In the first case we can usually shift each remaining
high degree by one. The difficulty is to accommodate the extra transverse
letters when the highest degrees are close to their cap. We shall move
several degrees together, using the principal specialization of a Schur
function. In the other cases we can introduce distinct
degrees. We count the choices in both directions.

\begin{proposition}\label{te:terminal}
Let $a\to\infty$, $a<N\le 2a$, and let $\beta=(q,\tau)$ be a
partition with $t=|\tau|$ and $U=q+t$. Suppose that for fixed
$c_q,c_*>0$,
\[
 U=o(a^2),\qquad q\ge c_q a^2/\log^2 a,\qquad
 c_*a\le t=o(a^2/\log^2 a).
\]
Fix an integer $K\ge1800$. At the first stop in each term of $I_N$,
after $s=c+\min(N-a,Kc)$ layers exposing $c$ slots, assume that
replacing $C_{a-c,N-s}$ by $C_{N-s,a-c}$ does not decrease
any coefficient needed for $s_\beta$. Then eventually
\[
                     [s_\beta] I_N\le [s_\beta] B_{N,a}.
\]
\end{proposition}

\subsection{Shifting a sum of degrees}
Keep $h=\lfloor\delta a\rfloor$ and $0<\epsilon<\delta/10^5$ as in
Section~\ref{su:section}. In the next lemma the indices are one less
than the high degrees of the target.

\begin{lemma}\label{te:band}
Let a multiset in $[h+1,a-1]$ have maximum at least $34h$, multiplicities
$n_i$ and cardinality at most $u_0=o(a)$. For $8h\le R\le16h$ put
\[
 m=\sum_{i>R}n_i,\quad D=\sum_{i>R}(i-R-1)n_i,\quad
 l=a-1-R,\quad
 b_j(\pi)=[y^j]s_\pi(1,y,\ldots,y^{l-1}).
\]
For at least $95\%$ of the integer cuts $R$, uniformly for $\pi\vdash m$
and integers $3\le e<\epsilon a$,
\begin{equation}\label{te:gain}
 b_{D-e+1}(\pi)+\lfloor e/2\rfloor b_{D-e+2}(\pi)
       \ge (2-o(1))b_D(\pi).
\end{equation}
The test for such a cut depends only on $R,m,D$ and the common bound
$u_0$.
\end{lemma}

\begin{proof}
Set $G_R=\sum_i(i-R)_+n_i$. Then $G_{R+1}=D\ge17h$ and
$G_R-G_{R+1}=m=o(D)$. Taking successive differences of $\log G_R$
and $\sqrt{G_R}$ gives
\[
 \sum_R\frac mD\le 2\log\frac{G_{8h}}{G_{16h+1}}\le4\log a,\qquad
 \sum_R\frac m{\sqrt D}\le3\sqrt{a u_0}.
\]
Keep cuts satisfying
\[
 \frac mD\le\frac{100\log a}{\delta a},\qquad
 \frac m{\sqrt D}\le(u_0/a)^{1/4}.
\]
The two conditions exclude at most $.04\delta a+o(a)$ of the $8h+1$
cuts. In particular $m^2=o(D)$ on the retained cuts.

Write $b_j=b_j(\pi)$, with $b_j=0$ for $j<0$. We may suppose
$\ell(\pi)\le l$. By the hook-content formula \cite[Ch.~I, \S3]{Mac},
\[
 \sum_j b_jy^j=y^{n_0}
    \prod_{\square\in\pi}
       \frac{1-y^{l+\operatorname{cont}(\square)}}
            {1-y^{\mathsf h(\square)}},
 \qquad n_0=\sum_i(i-1)\pi_i\le\binom m2 ,
\]
where $\mathsf h(\square)$ is the hook length. Applying the Schur functor
of shape $\pi$ to $\Sym^{l-1}\C^2$ and restricting to
$\mathrm{SL}_2$ gives a sum of weight strings with common midpoint
$m(l-1)/2$. Thus the $b_j$ increase weakly up to this midpoint and
are symmetric about it.

For $n_0<j\le m(l-1)/2$ and any integer $z\ge1$ we claim
\begin{equation}\label{te:difference}
 (j-n_0)(b_j-b_{j-z})+z b_{j-z}
       \le (mz+m^2)b_j .
\end{equation}
Logarithmic differentiation expresses $(j-n_0)b_j$ as the sum of
$H_0\sum_{v\ge1}b_{j-vH_0}$ over hook lengths $H_0$, less the analogous sum over
numerator exponents. Subtract the recurrence at $j-z$. The numerator
terms now contribute nonpositively. For a hook $H_0$, comparison of
$b_{j-z-vH_0}$ with $b_{j-(v+\lceil z/H_0\rceil)H_0}$ leaves at most
$H_0\lceil z/H_0\rceil b_j\le(z+H_0)b_j$. Summation proves
\eqref{te:difference}.

Take $j=\min(D,\lfloor m(l-1)/2\rfloor)$. Since $D\le m(l-1)$,
we have $j-z-n_0\ge D/4$ for $0\le z\le\epsilon a$ eventually.
A bound $b_{j-z}\ge\alpha b_j$ with $0\le\alpha\le1$ gives
$b_{D-z}\ge\alpha b_D$ by unimodality. For $z\le\sqrt a$,
\eqref{te:difference} gives a relative loss at most
$4(mz+m^2)/D=o(1)$. For larger $z$ use steps of length at most
$\lfloor D/(16m)\rfloor$, losing at most half at each step. Thus
\[
 b_{D-z}\ge 2^{-1-32mz/D} b_D\ge \tfrac12 a^{-1/4}b_D ,
\]
by the first cut condition and the choice of $\epsilon$.
For $e\le\sqrt a$ the two short shifts suffice in \eqref{te:gain}.
For $e>\sqrt a$ the second term alone suffices, using the last
bound also for a short shift.
\end{proof}

\subsection{Distinct new labels}
We record the counting argument used below. Suppose $2\le p=o(a)$
and we need $p$ distinct integers in an interval of length $O(a)$,
avoiding $o(a)$ prescribed integers and having a given integer sum. If their
mean lies at distance at least $\xi a$ from both endpoints for some
fixed $\xi>0$, there are at least
\begin{equation}\label{te:choices}
                         (\kappa a)^{p-1}/p!
\end{equation}
such sets for some $\kappa>0$ depending only on $\xi$. Indeed, choose
the entries in order, keeping each partial sum within $\xi a/4$ of the
corresponding multiple of the mean. At the last free choice also exclude
collisions for the determined final entry and at most one equality of the
last two. Each free choice still has at least $\kappa a$ possibilities.
Divide by $p!$.

We average uniformly over these sets. Conversely, suppose that among
$u'$ output positions only singletons can be new, and that specifying
any $p-1$ new labels determines the last. Each possible set has $p$
subsets of this size, none shared with another set. The sum of their
forward probabilities is at most
\begin{equation}\label{te:inverse}
 \frac1p\binom{u'}{p-1}\frac{p!}{(\kappa a)^{p-1}}
       \le \left(\frac{u'}{\kappa a}\right)^{p-1}.
\end{equation}
This applies also when the sum is specified after a strictly increasing
change of labels in the inverse count.

\begin{proof}[Proof of Proposition~\ref{te:terminal}]
Use the profiles and notation of Section~\ref{su:section}. Set $d=N-a$.
At a first stop $c,s=o(a)$, so the two residual characters have counts
and caps comparable to $a$. They are genuine through degree $U$ by
Lemma~\ref{tr:gap}. Make the stipulated exchanges. We may separate
one factor $h_N$ from its symmetric power by inclusion, then use the
one-sided Pieri bound of \S\ref{su:reverse} on the remaining
genuine factors. Every subsequent low factor has count and cap
comparable to $a$ and is needed only through degree $U$. Indeed even
after replacing a high factor by $x^i S(Y/x)$ its total degree is $i$.
All high counts are at most $U/h=O_\delta(q/a)=o(a)$, since $t=o(q)$.

\smallskip
\noindent\emph{One exposed slot.}
For $c=1$ the exchanged term is $h_N C_{N-p,a-1}$, with
$p=1+\min(d,K)$. Separate the degrees $h+1\le i\le a-1$ with counts
$n_i$ and associate to them the profile $\rho$ of labels $i+1$.
Let $u=\sum n_i$, $A=\sum(i+1)n_i$, $L=N-u$, $M=L-p$.
The following split applies to all small profiles and also to large
ones with maximum at most $34h$. For these profiles
put $l_0=L-h$ and write
\begin{equation}\label{te:split}
 C_{M,h}=C_{l_0,h}+\sum_{l_0<l\le M} B_{l,h}.
\end{equation}
Here $p<h$ eventually. We treat the first term, or $C_{M,h}$ itself
for a larger maximum, before considering the sum.

For a small profile work before the Pieri bound. Transfer one letter
from $h_N$ to each high position. In polynomial variables this applies
$w\cdot\partial_y$ once per high position $w$ with donor $y$.
Each map is injective by the two-variable strings, since the donor
degree is at least $L+1>34h$ before every transfer. The operators
commute, so the product preserves the required symmetries.
Lemma~\ref{tr:slots} gives $h_L C_{l_0,h}\preceq B_{L,H}$ since
$L-l_0=h$. The resulting labels determine the old list. This uses
each small profile at most once.

For a large profile put $m_0=l_0$ if \eqref{te:split} was used and
$m_0=M$ otherwise. After separating $h_N$ and enlarging the high factors
we bound the contribution by the coefficient of $x^q s_\tau(Y)$ in
\[
 x^{N+\sum i n_i} F_\rho C_{m_0,h}
    =\sum_{e\ge0}x^{A+L-e}\bar F_\rho h_e(Y) C_{m_0,h}.
\]
The sum over $e\ge\epsilon a$ costs $o(1)\mathcal M$ by
\eqref{su:bound}, since $a/3\le m_0\le L-2$. For the remaining
$e$ when the maximum is at most $34h$, take $e$ linear pure slots
of the target. Their factor is $h_e(Y)$, $e<k$ and $L-e\ge m_0$.
For a larger maximum do this just for $e=0,1,2$. By
Lemmas~\ref{tr:pure} and~\ref{tr:top}, these contributions fit
together in $J-\mathcal M^+$.

There remain $3\le e<\epsilon a$ with maximum label above $34h$.
Apply Lemma~\ref{te:band} to the indices $i$ with
$u_0=\lfloor U/h\rfloor$. At a retained cut $R$, keep the indices
$i\le R$ fixed and group the others by $m,D$. Include all multisets
in this group for an upper bound. The labels in the group sum to
$m(R+2)+D$. After removing this scalar power of $x$, their centered
factor is, by Cauchy's identity \cite[Ch.~I, \S4]{Mac},
\[
 \sum_{\pi\vdash m} b_D(\pi)\,\frac{s_\pi[S(Y/x)]}{S(Y/x)}.
\]
Indeed the degree labels contribute the alphabet $1,y,\ldots,y^{l-1}$
and we take the coefficient of $y^D$. The quotient in each summand
is a genuine character. The algebra on the mean of the $m$ variables
has character $S(Y/x)$ and trivial permutation action, so it factors
out before extracting the $\pi$-multiplicity.

Use $j=1$ or $2$ pure slots of total size $e$ and replace $D$ by
$D+j-e$. This preserves the scalar power since the low shift becomes
$L-j$, and the $M$ full slots fit since $M\le L-2$. One slot gives
$h_e(Y)$. Two give at least $\lfloor e/2\rfloor$ copies, one per
unordered positive split, including the top row of a symmetric square
for the equal split. Each pure multiset contains a nonlinear size.
At least one label exceeds $8h$ because $m>0$, so these terms belong
to $\mathcal M^+$. At a fixed cut the new list and its pure multiset
recover $j,e$ and the original group. By \eqref{te:gain} the cost
is at most $(2-o(1))^{-1}$ of the reserve at this cut. Average
each old list over its own retained cuts. All terms are positive and
each weight is at most $1/.95$ times the uniform weight on all cuts.
Since $1/(.95(2-o(1)))<3/5$ eventually, the bound so far, apart
from the small profiles, is
\begin{equation}\label{te:main}
                      J-\tfrac25\mathcal M^++o(1)\mathcal M.
\end{equation}

\smallskip
\noindent\emph{The other terms of \eqref{te:split}.}
For the term at $l$ the bound is $x^{N+\sum i n_i} F_\rho B_{l,h}$.
Add $p$ distinct new labels $d_i+1$ with $34h<d_i\le a-1$.
They are recognizable in the output, since all the old labels are
at most $34h$. Here and below take new labels in increasing order,
using the first as the origin for translation in $\bar F_{\rho'}$
of the output profile $\rho'$.

Split $B_{l,h}$ at pure count three, as in Lemma~\ref{tr:pure}.
For the remainder use
$x^{M-l}R^{\ge3}_{l,h}\preceq R^{\ge3}_{M,H}$.
For one or two pure slots with a nonlinear size keep their multiset
and enlarge the count and cap of the full factor. In either case
prescribe $\sum_i d_i=l$ and use transverse size zero on the new
labels. Indeed the high degree sum becomes $\sum i n_i+u+l+p$,
leaving exactly the scalar $x^{M-l}$ for enlargement.

For $j=0,1,2$ linear pure slots the full factor or the high factors
carry at least $(t-j)/2$ transverse letters. Apply the corresponding
test of \S\ref{su:reverse} on each summand, choosing the low one
in case of a tie. In the low test enlarge $C_{l-j,h-1}$ to
$C_{M-j,h}$ \emph{before} the test. Write $I$ for the total degree
removed, so $I=i$ for a high slot of original degree $i$.
Write $e$ for the transverse size of the mark and $j',f'$ for the
new pure count and sum. The second new label takes size $j+e-f'$.
The required sum is
\begin{equation}\label{te:single}
                 \sum_i d_i=l+I+j'-f'.
\end{equation}
Indeed after omitting the retained high indices and the remaining full
factor, the old and new powers of $x$ are
$N+l-j+I-e$ and $N+\sum_i d_i-j'-(j+e-f')$.

Both prescribed sums are between $N-3h-o(a)$ and $N+34h+O(1)$,
since $I\le34h$ and $f'\le h+2$. The mean has linear margins inside
$(34h,a-1]$, since
\[
 \frac a{K+1}\le\frac Np\le
              \max\{(a+1)/2,2a/(K+1)\}
\]
and $\delta<1/(10^7 K)$. Apply \eqref{te:choices}.
At a fixed output the new set determines $l$ in the unmarked case.
For fixed deletion degrees and pure multiset, \eqref{te:single}
determines $l$ in the marked case as well. Deleting the new labels,
undoing the shift and restoring any high deletion recovers the old
profile. In particular there is no additional sum over $l$.

Write $b_v$ for the output multiplicities, $u'=\sum b_v$ and $L'=N-u'$.
For a low deletion of $r$ slots, $M=L'$ and the common residual count
in \eqref{su:trace} is $L'-j-r$, which fits in $L'-j'$ since
$j'\le j+1$. This is why we enlarge before deleting. At fixed output
$l$ can vary with the deleted degrees, but $M=L'$ stays fixed. For a high deletion $M=L'-1$, so $l-j\le L'-j'$.
The retained count at index $i$ is bounded by $b_{i+1}$.
Thus the trace estimate applies with at most one new set per choice
of deletion degrees and the bounded alternatives above.
The labels above $34h$ identify the new set, so we use the
probability of that one set in \eqref{te:choices}. Since
$2\le p\le K+1$, the entire sum over $l$ costs
$O(a^{1-p})\mathcal M^+=o(1)\mathcal M^+$.

\smallskip
\noindent\emph{At least two exposed slots.}
Separate $h_N$ and enlarge the remaining high factors as before.
There are no old pure slots. Use the low or high test according to
which part carries at least $t/2$ transverse letters. Write $r=1,2$
for the number removed in a low test and $r=0$ in a high test.
The new pure slot has size $f\ge2$ and the second new label
carries $e-f$. Write $\chi=1$ for deletion of an ordinary high slot,
and $\chi=0$ otherwise. As above $I$ is the deleted total degree,
except that a separately ordered exposed slot already included in
the exposed sum contributes $I=0$.

\smallskip
\noindent\emph{Case $d\ge Kc$.}
Here $s=(K+1)c$. Fix the exposed multiset, of sum $D$ including $N$.
Order the other $c-1$ exposed slots by degree, forgetting their
symmetries for an upper bound. In $C_{N-s,a-c}$ let $u$ count the
ordinary high slots of degrees $i>h$, and $M=N-s-u$ the full low
slots of cap $h$. Shift each retained ordinary degree up by one.
Introduce $p=s+r+\chi-1$ distinct new labels in $(4h,a]$ avoiding
the shifted labels, of sum
\begin{equation}\label{te:sep}
                       D-(N-s)+r+\chi+I-f .
\end{equation}
Indeed $L'=N-u+\chi-p=M-r+1$, leaving $M-r$ full slots.
The gain from ordinary shifts and the low shift is
$u-\chi+M-r=N-s-r-\chi$, giving \eqref{te:sep}.
After the first two new labels there is room for each surviving
ordered slot in order. Put transverse size zero on unused labels.

The sum lies between $(c-1)N-O(sc)-h$ and $cN+2h+a+O(s)$,
using $c(N-s+1)\le D\le cN$. Since $c\ge2$ and $s=o(a)$,
the mean lies between $a/(4(K+2))$ and $4a/K$ eventually.
Apply \eqref{te:choices}, excluding only $o(a)$ labels.
For fixed deletion degrees, test type and pure size, the sum is
known. Given the new set, undo the unit shifts and restore any
deleted slot. For a low test the common residual count is $L'-1$.
For an ordinary high test use the bound $b_{i+1}$ as before.
If the deleted slot was ordered, its name costs at most $c-1$
choices. There are at most $\binom{s+c}{c}=\exp(O_K(c))$ exposed
multisets. Since $u'\le U/h$ and $p-1\ge(K+1)c-2$, the trace
estimate and \eqref{te:inverse} bound this part by
\[
 \mathcal M^+\sum_{c\ge2}\exp(O_K(c))
          \left(\frac{U}{h\kappa a}\right)^{(K+1)c-2}
       =o(1)\mathcal M^+ .
\]

\smallskip
\noindent\emph{Case $d<Kc$.}
Now $s=c+d$, $d=o(a)$, and the exchange is equality.
Keep all high slots other than the separated $h_N$ symmetric within
each original degree. This is possible because the stop was between
complete degree layers. Write $u$ for their count before deletion and
$M=a-1-u$. Here all high slots are ordinary.

The unit shift can now send a label beyond $a$. We therefore move
the highest layers into the allowed interval, keeping distinct
layers separate so that their multiplicities can be recovered.
Call $[N-2d-2,N]$ the upper interval and let $U'$ count its retained
slots after deletion. If $s\le2d+3$ then $U'\ge c-2$. Otherwise, by
failure to stop after $2d+3$ layers, the count exposed by then exceeds
$d+3$ since the stopping target is at most the count plus $d$.
Consequently either $U'\ge d/(3K)$, using $c>d/K$, or $U'=0$.
In the latter case $c=2$, $d<2K$ and we deleted a high slot of
degree $I=a+O_K(1)$.

Start retained slots below the upper interval at $i+1$.
Insert the occupied retained upper layers in increasing order of
their original degrees. For a layer of multiplicity $m$ choose an
integer $j$ uniformly with
\[
 \frac{ad}{10^4KU'}+\frac{a}{64m}
       \le a-j\le
 \frac{ad}{10^4KU'}+\frac{a}{32m}.
\]
Choose a vacant integer $z\in[a/4,a/2]$ uniformly. Move $(z,j]$
one step left and put the whole layer at $j$. There are
$\gtrsim a/m$ choices of $j$, each above $a/2$, and $\gtrsim a$
choices of $z$, since $m\le u=o(a)$. No two layers merge.
Let $g(i)$ be the final label of a retained degree $i$ of
multiplicity $m'_i$, and put
\[
                  \Delta=\sum_i m'_i(i+1-g(i)).
\]
If $U'>0$ the common term in the intervals contributes $ad/(10^4K)$.
The terms depending on $m$ contribute at most $a(2d+3)/32\le5ad/32$.
The original offsets $i+1-a$ of upper labels and all intervening
moves contribute $O(du)=o(ad)$. Hence
\[
            ad/(2\cdot10^4K)\le\Delta\le ad/5.
\]
If $U'=0$, then $\Delta=0$.

A test deletes either one or two low slots or one high slot, so
$r+\chi\in\{1,2\}$. Take $p=d+r+\chi$ distinct new labels in $(4h,a]$,
avoiding all placed labels, of sum
\begin{equation}\label{te:crowd}
                       d+1+\Delta+r+\chi+I-f .
\end{equation}
Again $L'=N-u+\chi-p=M-r+1$. The sum follows by subtracting the
gain $u-\chi+M-r-\Delta$ from $N+I-f$.
For $U'>0$, $0\le I-f\le\max(N,2h)=a+o(a)$, so the mean is at
least $a/(6\cdot10^4K)$ and at most
$(d/5+1+o(1))a/(d+1)+O(1)$. For $U'=0$ use $d<2K$,
$I=a+O_K(1)$ and $f\le h$. Both endpoints have linear margins
even when $d=1$, so \eqref{te:choices} applies.

\smallskip
\noindent\emph{Undoing the insertions.}
Fix the output, test type and pure size $f$. We do not yet know
which of the final singletons are new. Guess only the subset of the
$2d+3$ upper degrees retained with positive multiplicity. Undo
their insertions in reverse order, carrying \emph{all} occurrences,
each tagged by its final label $v$. At each step choose the possible
$j,z$, remove all tags at $j$ to the designated upper degree, then
shift $[z,j-1]$ right by one.

In any compatible history the old layers follow their true inverse
regardless of the extra tags. Indeed the inserted layer is at $j$
when that step is undone. Vacating $j$ makes the shift injective on
the surviving labels, even if an extra tag is now at $z$. Induction
therefore keeps the extra tags disjoint from the old layers and none
can be removed. In particular the current multiplicity $m$ at $j$
is the actual inserted multiplicity. The forward weight of this
choice of $(j,z)$ is at most $C_2m/a^2$ for a fixed $C_2$,
independently of the unknown new set. Summing over at most $a$
values of $z$ and then over $j$ costs at most $C_2u'/a$ per step,
since the current multiplicities sum to at most $u'$.

Fix such a reverse sequence. Let $F(v)$ be the assigned upper degree
of a removed tag or the final inverse position minus one for a tag
never removed. On the latter labels $F$ is strictly increasing.
Set $\Delta_{\rm all}=\sum_v b_v(F(v)+1-v)$. For a proposed new set
$\mathcal R$ of $p$ never removed singletons, its contribution must
be subtracted from $\Delta_{\rm all}$ to recover $\Delta$.
Thus \eqref{te:crowd} becomes
\[
 \sum_{v\in\mathcal R}(F(v)+1)
               =d+1+\Delta_{\rm all}+r+\chi+I-f.
\]
For fixed deletion degrees the right side is known. Strict increase
now permits \eqref{te:inverse}. Discard the new set, restore any high
deletion and the separated $h_N$, and read the first stop from this
high multiset. All exposed degrees are high since $s=o(a)$.
There is consequently no further choice of $c$.

For a low test the common residual count is $L'-1$.
For a high test the retained occupation at $i$ is at most
$\sum_{F(v)=i} b_v$, independently of $\mathcal R$. These bounds sum
to $u'$. Apply the trace estimates of \S\ref{su:reverse} at each fixed reverse sequence,
then sum the products of the forward insertion weights and finally
sum over the subsets of upper degrees. Each retained upper degree
costs $C_2v_0$, where $v_0=u'/a=o(1)$. By the binomial theorem
we obtain a fraction of $\mathcal M^+$ bounded by a constant times
\[
 (1+C_2v_0)^{2d+3}(v_0/\kappa)^{p-1}
   \le \big((1+C_2v_0)^5 v_0/\kappa\big)^d=o(1)
\]
uniformly in $d\ge1$.

Combining these bounds with \eqref{te:main}, the contribution beyond
the direct use of small profiles is at most
$J-(2/5-o(1))\mathcal M^+$. The actual contribution of large profiles
to $[s_\beta]B_{N,a}$ is at least $J-o(1)\mathcal M$ by
Proposition~\ref{su:supply}. Since $0\le\mathcal M\le\mathcal M^+$,
the comparison holds also when the reserve vanishes.
\end{proof}
\section{Concluding remarks}

Can one extend Theorem~\ref{th:increment} to sublinear transverse
area when the gap grows? More precisely, for $d\to\infty$, $d\le a$,
$a^2/(\log a)^2\le q=o(a^2)$ and $1\le t=o(a)$, is
\[
         D_{a+d}(\beta)\ge D_{a+d-1}(\beta)
\]
eventually? For $t=0$ both sides vanish by Hermite reciprocity,
as the two binary weight enumerators count partitions in transposed
rectangles. The estimates proposed in \cite{Pole,Area} address the
signs separately. Comparing successive orders would need control
of the difference even when a relative gain tends to zero.
Lemma~\ref{su:test} uses a linear lower bound on the transverse area.

A separate question is whether one can give an explicit upper bound
on the smaller order of a counterexample. Such a bound, even a very
large one, would combine with the quadratic comparison of \cite{PengQ}
to give a finite test. The thresholds in Table~\ref{tab:prior} and the
subsequence argument in Proposition~\ref{prop:form} do not supply it.

\section*{AI statement}
AI models assisted with the proofs, calculations, writing and review
(OpenAI GPT-6.3 Astra and GPT-6 in Codex, Anthropic Claude Fable 5.2
and Claude Opus 5.5, and Google Gemini Carbon).
The author takes full responsibility for all mathematical results and
the contents of this manuscript.

\appendix
\section{A local character estimate}\label{sec:angular}

We prove Lemma~\ref{lem:filter}. The insertion bound below also
gives the rank increase in Section~\ref{sec:spread}. Two features of the estimate are
important. The operator is chosen before the additional phases, and
the bound is on the scale of a single weight multiplicity. Replacing
this multiplicity by the dimension would be too expensive when only
two letters move.

\subsection{Inserting a part}
Use $D(\eta),K(\eta)$ for dimension and maximum weight multiplicity
in the rank given by the length of a list, including zeros.
A common determinant twist leaves both unchanged.

\begin{lemma}\label{lem:insert}
Insert an integer $h$ into a weakly decreasing integral list $\eta$
of length $p\ge1$ in decreasing order, obtaining $\gamma$.
For $W=\gamma_1-\gamma_{p+1}$,
\[
 \log\frac{K(\gamma)}{K(\eta)}
 \ge \frac{\log K(\eta)}{2p}
      -\frac{p+1}{2}\log\zeta(2)-\log(W+1).
\]
\end{lemma}
\begin{proof}
Consider the Gelfand--Tsetlin patterns with top row $\eta$ and a
fixed weight of multiplicity $K(\eta)$. At level $j$ split the row $x$
into the two partitions
\[
             P_i=(x_i-h)_+,\qquad N_i=(h-x_{j+1-i})_+ .
\]
These give two chains of horizontal strips, with the lengths of the
two partitions summing to at most $j$ at level $j$. Conversely
$x_i=h+P_i-N_{j+1-i}$ recovers interlacing from the two strip conditions.
The level sum is $jh+|P|-|N|$.

Split step $j$ in both chains by cutting each row increment independently
into two parts. Every cut works since the original strip is horizontal.
The intermediate lengths still sum to at most $j$. With one extra level
the final pair represents $\gamma$. Deleting the inserted level
recovers the old pattern. The two new weight entries sum to the old
one plus $h$ and each lies between the extreme parts of $\gamma$.
Thus for fixed $j$ at most $W+1$ weights occur. Writing $p_j$ for
the product of one plus each row increment in both strips, we obtain
$K(\eta)\mathbb E p_j\le(W+1)K(\gamma)$ for a uniform input pattern.
At step $j$ pad both lists of row increments to length $j$.
These $p(p+1)$ nonnegative integers determine the pattern, so $\sum_{\rm patterns}\prod_j p_j^{-2}\le\zeta(2)^{p(p+1)}$.
The arithmetic--geometric mean inequality gives
$\log K(\eta)\le p(p+1)\log\zeta(2)+2\sum_j\mathbb E\log p_j$.
Apply Jensen's inequality and the preceding bound.
\end{proof}

\begin{lemma}\label{lem:split-list}
Fix $A,C>0$. For large $r$, let $r\le m\le2r$ and
$\log(1+\xi_1)\le Cr$ for a partition on $m$ letters.
Divide the shifted entries $x_i=\xi_i+m-i$ into two lists indexed
by $I,J$ of sizes $1\le u\le v$, and remove each list's own staircase
to give $\xi^I,\xi^J$. For $M_0$ sufficiently large in terms of $A,C$,
\[
 \log D(\xi)\ge M_0r^2\quad\Longrightarrow\quad
              D(\xi^I)K(\xi^J)\le e^{-Auv}K(\xi).
\]
\end{lemma}
\begin{proof}
Put
\[
 Z=\log\frac{D(\xi)}{D(\xi^I)D(\xi^J)},\qquad
 Y=\sum_{i\in I,j\in J}\log(1+|x_i-x_j|/m).
\]
Then $Y\le Z+O(uv)$ and $\log D(\xi^I)\le (u-1)Y/v+O(uv)$.
Indeed the quotient of staircase products is
$\prod_{i=1}^u\prod_{j=1}^v(i+j-1)\le m^{uv}$, and for fixed $i$
the sum of $\log(1+m/|i-j|)$ over $j\ne i$ is $O(m)$.
This proves the first inequality by the Weyl formula.
For the second, bound each internal logarithm by the sum of the
two logarithms through a member of $J$ and average over that member.
Restoring the Weyl denominators costs at most
$\sum_{k<u}(u-k)\log(m/k)=O(um)$.

The logarithm of the number of weights of any ordinary sublist of
$\xi$ is bounded by $C_1r^2$, by counting possible coordinates.
If $Z\ge(C_1+A)r^2$ the result follows since $uv\le r^2$.
Otherwise $Y=O_{A,C}(r^2)$ and $\log D(\xi^I)=O_{A,C}(ur)$.
Thus $\log D(\xi^J)\ge(M_0-O_{A,C}(1))r^2$.
From the unshifted sublist $\eta=(\xi_j)_{j\in J}$ one obtains $\xi^J$
by adding at most $u$ initial vertical strips, one for each deleted
index. Indeed each retained part gains the number of deleted parts
below it. Pieri gives $D(\xi^J)\le2^{uv}D(\eta)$ and, at a single weight
in the same tensor product, $K(\xi^J)\le2^{uv}K(\eta)$.
Reinsert the deleted ordinary parts one at a time. Dimension cannot
decrease by interlacing. Every intermediate logarithmic maximum
multiplicity is at least $(M_0-O_{A,C}(1))r^2$. Each insertion gains
at least $(M_0/4-O_{A,C}(1))r$ in the logarithm by
Lemma~\ref{lem:insert}. Taking $M_0$ large proves the assertion.
\end{proof}

\subsection{A multiplier of small angular support}
Let $R$ be the $r$ fixed letters and $\Delta_R$ their Vandermonde.
On characters define $I-B$ by $\Delta_R^{-1}T_f\Delta_R$, where
$T_f$ is the Fourier multiplier with symmetric symbol
$f\colon\Z^r\to[0,1]$. By the Weyl formula this gives the scalar
$f(\eta+(r-1,\ldots,0))$ on type $\eta$.
Fix a small $\kappa>0$ relative to the gaps between the arcs.
We require the convolution kernel of $T_f$ to be supported on
translations of at most $\kappa$ in each angle.

For $h\in\Z^r$ put
$\Phi(h)=\sum_{i<j}\log(1+|h_i-h_j|/r)$.
On shifted parts this differs from $\log D(\eta)$ by $O(r^2)$,
by summing $\log(r/(j-i))$ and using $|h_i-h_j|\ge j-i$.
Let the $Y_i$ be independent integers with masses proportional to
$\operatorname{sinc}(\kappa j/(2r))^{2r}$ at $j$, where
$\operatorname{sinc}(x)=\sin(x)/x$ with value one at zero.
Their Fourier series are supported on $[-\kappa,\kappa]$ by convolution
of $2r$ uniform intervals. Splitting at $|j|=4r/\kappa$ and using
the power tail gives $\mathbb E(1+|Y_i|/r)^r\le e^{O_\kappa(r)}$.
Applying the triangle inequality in both directions to each pair gives
\[
       \mathbb E\exp|\Phi(h+Y)-\Phi(h)|\le e^{O_\kappa(r^2)} .
\]
Take $f(h)$ to be the probability that $\Phi(h+Y)\ge Hr^2$ and
$\|h+Y\|_\infty\le e^{2061r}$. Its kernel is a finite trigonometric
polynomial times the product of the indicated series, hence integrable
with the required support. For arbitrary fixed $M_0,A_0$ choose $H$
so large that $f\le e^{-A_0r^2}$ on types with
$\log D\le M_0r^2$. Then choose $M$ large enough to obtain
part~1 of Lemma~\ref{lem:filter}. Indeed the outer cutoff costs less
than $e^{-1024r^2}/2$ for largest part $\le e^{3r}-1$, by the same
one-coordinate tail bound and a union bound.

\subsection{Two cuts of the circle}
For part~2 delete additional phases outside the two arcs by
single-letter branching, which commutes with $B$. For the resulting
types $\gamma$ from $\xi$,
\[
      \sum_{\rm paths}K(\gamma)\le(1+|\xi|)^l K(\xi).
\]
At fixed deleted degree the remaining balanced content is common to
all children. Summing their contributions therefore costs at most
one maximum multiplicity of the parent, and the assertion follows by
iteration. This factor is $e^{O(rl)}$. For $\log D(\gamma)\le M_0r^2$
every $R$-constituent satisfies the same bound. The multiplier is
at most $e^{-A_0r^2}$ and summing additional weights costs at most
$(1+|\xi|)^l$ again. Choose $A_0$ large enough to absorb both costs.

For larger $\gamma$ we localize the original angles of $R$ by a
partition of unity. Write $\|g\|_{\mathcal A}$ for the sum of absolute
Fourier coefficients. On each piece two cuts in the gaps separate the
arcs, dividing all letters into groups of sizes $u\le v$ with
$uv\gg rl$. We need the sum over pieces of the product of the bump
norms and the norms of reciprocal chords between opposite original
$R$-letters to cost at most $e^{O(uv)}$ for given $u,v$.

Move the cuts together on two tracks of length $d$, at distance
at least $d$ from both arcs and from each other, with $\kappa<d/10$.
Start each coordinate with a smooth partition at support diameter
$d/1000$. At an interval of parameter length $b$, active coordinates
have support diameter at most $b/1000$. Consider three subintervals
of length $b/12$ starting at offsets $0,b/3,2b/3$. Each active
coordinate comes within $b/100$ of a cut on at most one subinterval.
On each piece separately, choose a subinterval where at most a third
do so. Refine just those
coordinates at one twelfth the mesh and retire the rest. A retired
coordinate stays on its side and at distance at least $b/100$ from
the final cuts. The sum of active counts is $O(r)$.

Use periodized scaled translates of smooth bumps forming a partition
of unity. Their coefficient bounds $O(b)(1+b|j|)^{-2}$ follow by two
integrations by parts. Thus the norms are bounded and each refinement
has bounded branching per active coordinate. The sum of the product
norms is $e^{O(r)}$. A reciprocal chord at angular distance at least
$\epsilon$ has a smooth extension of norm $O(\epsilon^{-3})$, by
cutting it off below $\epsilon/2$ and integrating twice in the angle
difference. Charge each opposite chord to its endpoint in the larger
group. If that endpoint retired at depth $k$, its distance from either
cut is at least $(d/100)12^{-k}$. Each endpoint pays for at most $u$
chords and the sum of $1+k$ is $O(r)$. This proves the claimed cost,
as $v\ge r/2$.

\subsection{Cancellation of the translated denominators}
Write $z'$ for translated $R$-variables, $w$ for additional phases,
and $R_1,R_2$ for the fixed letters in the smaller and larger groups,
and $w_1,w_2$ for the corresponding lists of additional phases.
Chords in the alternant are complex differences.
A translated variable can cross a cut but stays at angular distance
at least $d-\kappa$ from every opposite additional phase. Translated
$R$-variables need not stay apart.

For $p$ variables at chord distance $\ge\epsilon$ from $w$,
$\prod_{i\le p}(z'_i-w)^{-1}$ is a sum of rational $U(p)$ characters
with absolute coefficients weighted by dimension totaling at most
$C_\epsilon^p$. To see this, take the analytic mean in
$w'=w(1+\delta v')$ over $|v'|=1$, with $0<\delta<\epsilon/2$,
multiplying the integrand by
$(1-v'/v_+)^p(1-v'/v_-)^p$ where $|v_\pm|=|1+\delta v_\pm|=1$.
This preserves the value at zero. For $|w'|>1$ use the complete
symmetric series in $z'_i/w'$. For $|w'|<1$ use the series in
$w'/z'_i$ with inverse determinant twist. The dimension cost in
either case is $\big||w'|-1\big|^{-p}$. Since
\[
        \big||w'|-1\big|=
        \frac{\delta|v'-v_+||v'-v_-|}{|w'|+1},
\]
the polynomial factor cancels the singularities. This proves absolute
summability, with coefficients independent of the $R$-angles.

Expand the Weyl numerator for $\gamma$ by the two groups. For each
assignment $I,J$ of its shifted entries, multiplication by $\Delta_R(z')$
cancels all opposite translated $R$-chords. Up to sign the remaining
term is
\[
 \Delta_{R_1}(z')\Delta_{R_2}(z')\,
 \chi_{\gamma^I}(z'_{R_1},w_1)\chi_{\gamma^J}(z'_{R_2},w_2)
                   C_{\rm mix} C_{\rm add},
\]
where $C_{\rm mix}$ and $C_{\rm add}$ are the reciprocal opposite
chords involving one and two additional phases, respectively.
The expression extends to repeated phases by continuity.
The preceding expansion for $C_{\rm mix}$ and direct bounds for
$C_{\rm add}$ cost $e^{O(uv)}$.

Restrict the characters to the two fixed groups and the additional
circles, and tensor with the rational characters. On each constituent
times the two alternants, $T_f$ acts by a scalar of modulus at most
one, since the frequencies are permutations within each group.
The series for $C_{\rm mix}$ converges absolutely and uniformly on
the whole torus by the dimension bound. It agrees with $C_{\rm mix}$ on all translates of the
piece by angles of size at most $\kappa$, as required on the support
of the kernel. Since the kernel is integrable we may apply the multiplier
term by term. Divide by the original within-group
Vandermondes off a null set. The remaining original reciprocal chords
are exactly those bounded in the preceding subsection.

Taking absolute values now, the scalars do not enlarge the coefficient
majorant because the branching, tensor and weight multiplicities are
nonnegative. For the smaller group use the full dimension. For the larger group fix a frequency $\alpha$ on $R_2$ and an
additional weight $\beta$. Tensoring with a rational module $T$
on $R_2$ gives the bound
\[
 \sum_\nu(\dim T_\nu)\operatorname{mult}_{\gamma^J}(\alpha-\nu,\beta)
       \le(\dim T)K(\gamma^J).
\]
Only the original polynomial factor contributes additional weights,
at most $(1+|\xi|+4r^2)^l$.
Apply the bumps to the original angles after convolution.
Including at most $2^{2r}$ assignments, the bound is
$\max_{I,J}e^{O(uv)}D(\gamma^I)K(\gamma^J)$. Since $uv\gg rl$,
Lemma~\ref{lem:split-list} absorbs the branching cost and gives
the required decay by taking $M_0$ large before fixing $H,M$.
This proves Lemma~\ref{lem:filter}.
\end{document}